\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[a4paper,margin=28mm,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,mathtools,graphicx,booktabs,longtable,array,verbatim,fancyvrb,tabularx,enumitem,multirow}
\usepackage[dvipsnames]{xcolor}
\definecolor{Ocean}{RGB}{12,71,96}
\usepackage[hypertexnames=false,breaklinks,colorlinks,linkcolor=Ocean,citecolor=Ocean,urlcolor=Ocean,pdftitle={Hurwitz generation of the finite simple groups of type E7},pdfauthor={Li Haoye}]{hyperref}
\allowdisplaybreaks
\newsavebox{\mathcache}
\newcommand{\Fit}[1]{\sbox{\mathcache}{\(\displaystyle #1\)}%
\[\ifdim\wd\mathcache>\linewidth\resizebox{\linewidth}{!}{\usebox{\mathcache}}\else\usebox{\mathcache}\fi\]}
\newcommand{\Heading}[1]{\par\medskip\noindent\textbf{#1}\enspace}
\newcommand{\parthead}[1]{\section*{#1}}
\setlist{itemsep=2pt,topsep=4pt}
\author{Li Haoye}
\date{}

\title[Hurwitz generation of \(E_7(q)\)]{Hurwitz generation of the finite simple groups of~type~\(E_7\)}
\subjclass[2020]{Primary 20D06; Secondary 20G40, 20F05, 20C33}
\keywords{Hurwitz group, triangle group, exceptional group, Chevalley group, adjoint module}
\begin{document}
\begin{abstract}
For every prime power \(q\) we construct generators of the finite simple group \(E_7(q)\) of orders two and three whose product has order seven. In odd characteristic the exhibited lifts generate the simply connected group and have orders \(4,3,7\). We compress the adjoint action to the image of a seven-term sum and use word traces and power tests to exclude proper images. In small characteristics we deform pairs with fixed product. In large characteristics we use four-spaces in an eight-dimensional model and an inner twist. In characteristic two we work on the simple quotient of the Lie algebra. Finite certificates cover the ranges below the counting bounds.
\end{abstract}
\maketitle
\tableofcontents
\section*{Introduction}
A finite group is a Hurwitz group if it is generated by an involution and an element of order three with product of order seven. Equivalently it is a nontrivial quotient of
\Fit{\Delta=\langle a,b\mid a^2=b^3=(ab)^7=1\rangle}
This formulation asks for generation over a specified field. An absolutely irreducible pair can still be defined over a smaller field. There is a further issue for \(E_7\): on its 56-dimensional module a lift of the involution may have order four.

Pierro \cite[Theorem 5]{Pierro} established generation over the field of two elements. We give a construction covering every larger field. The method separates three questions. Do the matrices lie in the right rational form of the group? Is their adjoint action absolutely irreducible? Can their image lie in a proper subgroup despite this irreducibility? We impose all the resulting tests on a single parameter.

There are two reductions in dimension. Inside the endomorphisms of the minimal module we take the Lie algebra of dimension 133, removing a central line in characteristic two. We then work on the image of a sum of seven operators. This gives a projection of rank 18 in characteristic two. In the odd-characteristic deformations we use an image of dimension 19, even when the sum has square zero in characteristic seven. Section~\ref{sec:recognition} explains why this is possible. Sections~\ref{sec:even} and~\ref{sec:roots} treat the even fields and four small odd fields. Sections~\ref{sec:small} and~\ref{sec:large} give the deformations and the choices of parameters. Section~\ref{sec:cover} checks that the ranges meet. The appendix records the root words.

\section{The groups and the main result}\label{sec:main}
Let \(G\) be split and simply connected of type \(E_7\), with central quotient \(\pi:G\to G_{\rm ad}\). Put
\Fit{q=p^f,\qquad \widetilde S=G(\mathbf F_q),\qquad S=\pi(\widetilde S)=\widetilde S/Z(\widetilde S),\qquad |Z(\widetilde S)|=(2,q-1).}
Thus \(S\) is simple. For odd \(q\) its index in \(G_{\rm ad}(\mathbf F_q)\) is two \cite[\S2.1]{Craven}. Calculations in the simply connected group use the faithful 56-dimensional minimal module. Adjoint calculations use the Lie algebra or the indicated simple quotient.

\Heading{Main theorem.} For every prime power \(q\) there exist \(X,Y\in\widetilde S\) such that
\[
\begin{aligned}
\langle X,Y\rangle&=\widetilde S,&
(|X|,|Y|,|XY|)&=\begin{cases}(2,3,7)&p=2,\\(4,3,7)&p\ne2,\end{cases}\\
&&(|\pi X|,|\pi Y|,|\pi(XY)|)&=(2,3,7).
\end{aligned}
\]
In particular \(S\) is Hurwitz. In odd characteristic \(X^2=-I\) for the displayed pair. Whether the covering group then admits a different generating pair of type \((2,3,7)\) is left open here.

\Heading{Lemma 1 (lifting).} In odd characteristic a pair of type \((2,3,7)\) in \(S\) has a unique lift satisfying \(Y^3=(XY)^7=I\). If the pair generates \(S\), this lift generates \(\widetilde S\).
\begin{proof}
Choose the sign of \(Y\), then that of \(X\). Odd powers determine both choices uniquely, and \(X^2\in\{I,-I\}\) is independent of sign. For \(K=\langle X,Y\rangle\), surjectivity gives \(KZ(\widetilde S)=\widetilde S\). Since \(\widetilde S\) is perfect, \(\widetilde S=K'\le K\).
Conversely, in a nontrivial image satisfying the triangle relations the orders are exact, since collapse of any one leaves two coprime orders for the same cyclic group. Such an image is perfect since \(2x=3y=7(x+y)=0\) implies \(x=y=0\) in its abelianization.
\end{proof}

\section{Recognition and parameter selection in odd characteristic}\label{sec:recognition}
\subsection{Proper subgroups after absolute irreducibility}
\Heading{Lemma 2 (a sufficient test).} Suppose \(p\) is odd and \(X,Y\in\widetilde S\) satisfy \(X^2=-I,\ Y^3=(XY)^7=I\). The following conditions imply all conclusions of the main theorem for this pair.
\begin{enumerate}
\item The action on the 133-dimensional adjoint module is absolutely irreducible.
\item A word trace on the minimal or adjoint module generates \(\mathbf F_q/\mathbf F_p\). One may instead use a characteristic polynomial coefficient. The condition is automatic over prime fields.
\item One word \(w\) in the projected group satisfies \(w^j\ne1\) for all \(j=4,18,57,63\). For \(q=5\) also exclude \(M_{22},\mathrm{HS},\mathrm{Ru}\). A projected word of prime order greater than 29 suffices in place of this entire item.
\end{enumerate}
\begin{proof}
Write \(H=\pi\langle X,Y\rangle\). It is nontrivial by (1) and perfect by Lemma 1. If it normalizes a proper positive-dimensional connected algebraic subgroup over the algebraic closure, take the reduced subgroup. Its Lie algebra has dimension strictly between 0 and 133 and is invariant. This argument also applies in the presence of a unipotent radical. Apply Liebeck and Seitz \cite[Theorem 1(ii), Table 1.1]{LS}, using the full adjoint module. In the same-type case and in the remaining rows \(F^*(H)\) is nonabelian simple. Its centralizer is trivial and its outer automorphism group soluble. Hence \(H=F^*(H)\).

In the same-type case the group is the derived subgroup of a Frobenius fixed point group. There is no diagram twist, and Lang's theorem \cite[corollary to Theorem 1]{Lang} removes the inner twist. Thus the group is geometrically conjugate to \(E_7(p^a)\). The formula
\Fit{|E_7(u)|=\frac{u^{63}}{(2,u-1)}\prod_{j\in\{2,6,8,10,12,14,18\}}(u^j-1)}
gives \(a\le f\). Lift the conjugator over the algebraic closure. The derived subgroup in question is the image of the simply connected rational points. Both lifts of each element are therefore defined over \(\mathbf F_{p^a}\) in these coordinates. All word polynomial coefficients on both modules belong to \(\mathbf F_{p^a}\cap\mathbf F_q\). Condition (2) forces \(f\mid a\), so equality of orders gives \(H=S\).

The other rows leave \(\mathrm{PSU}_3(8)\) and, in characteristic five, the three sporadic groups of (3). For an element lifted to \(\mathrm{SU}_3(8)\) the eigenvalues are stable under \(\lambda\mapsto\lambda^{-8}\). On a triple orbit determinant one gives exponent \(1-8+64=57\); a double orbit gives 63 and a singleton gives a divisor of 9. A repeated root in a block of length two costs at most a factor two on the singleton part. For a block of length three the semisimple part is scalar and the projective order divides four. Thus the four powers of the \emph{same} word exclude this group.

In characteristic five the lifted involution squares to \(-I\), so the double extension is nonsplit. By Craven \cite[Propositions 5.3, 5.4 and 5.6, pp.~23--24]{Craven} the relevant geometric classes of these double covers have prime-field representatives. For \(f>1\) their word traces and characteristic polynomial coefficients contradict (2). The prime field is treated in \S4.2. The four group orders are
\Fit{5515776,\quad443520,\quad44352000,\quad145926144000,}
Their prime divisors are at most 29. Apply Lemma 1.
\end{proof}

\subsection{Compression and a common parameter}
\Heading{Lemma 3 (the seven-term sum).} On the adjoint module \(V\), put \(R=\operatorname{Ad}(X)\) and \(S_0=\operatorname{Ad}(XY)\). Take a full rank factorization over the ground field \(k\),
\Fit{M=\sum_{j=0}^6 S_0^j=CL,\qquad C:k^r\hookrightarrow V,\qquad L:V\twoheadrightarrow k^r.}
Suppose over the algebraic closure that the word images of \(\operatorname{im}C\) span \(V\) and a collection of matrices \(Lw(R,S_0)C\) acts irreducibly in dimension \(r\). Then \(V\) is irreducible. Below we verify \(r=19\) in the applications.
\begin{proof}
The integral invariant Chevalley form pairs opposite roots by units and has Cartan determinant two. It stays nondegenerate also in characteristic three. The sum is self-adjoint, with \(M^2=7M\) and \(LC=7I_r\). If \(M\) kills a nonzero submodule \(W\), invariance makes \(W\) orthogonal to every word image of \(\operatorname{im}M\), a contradiction. Thus \(W\cap\operatorname{im}C\ne0\). Its preimage under \(C\) is invariant under each compressed word since \(CLwC=MwC\). It is all of \(k^r\) after scalar extension. The spanning condition gives \(W=V\). This includes characteristic seven, where \(M^2=0\).
\end{proof}

\Heading{Lemma 4 (simultaneous choice).} The union of proper subfields has size less than \(p\sqrt q/(p-1)\). Given nonzero polynomials of total degree sum \(b\), we can avoid their zeros and require the value of another nonconstant polynomial of degree \(d\) to generate the field whenever
\Fit{q>b+d\,p\sqrt q/(p-1)}
If that polynomial permutes the field we can replace \(d\) by one.
\begin{proof}
Sum the field sizes over degrees at most \(\lfloor f/2\rfloor\). Each forbidden value costs at most \(d\) preimages. Remove also the roots of the other polynomials.
\end{proof}

\section{Fields of characteristic two}\label{sec:even}

\Heading{Even-field theorem.} Temporarily write \(G=E_7(q)\), \(q=2^f\), \(f\ge1\). There are elements with
\Fit{\langle X,Y\rangle=G,\qquad (|X|,|Y|,|XY|)=(2,3,7).}
Both the kernel of the map from the simply connected finite group and the index in the adjoint rational points have order one. The case \(f=1\) follows from Pierro \cite[Theorem 5, p.~2]{Pierro}. For all \(f\ge2\) we specify the pair and a trace on the minimal module, and exclude maximal subgroups on the adjoint quotient. We use right actions on rows.

\subsection{Preserving the relations}
\Heading{Lemma 3.1.} Suppose \(X_0^2=Y^3=Z_0^7=I\), \(Z_0=X_0Y\), in a matrix group in characteristic two. Assume the group contains all \(I+tB\) over the field and
\Fit{BX_0=X_0B,\qquad B_i=Z_0^iBZ_0^{-i}\quad(0\le i<7),\qquad B_i B_j=0\quad(0\le i,j<7),\qquad \sum_{i=0}^6 B_i=0.}
Then \(X(t)=(I+tB)X_0\) satisfies \(X(t)^2=I\) and
\Fit{(X(t)Y)^7=\left(\prod_{i=0}^6(I+tB_i)\right)Z_0^7=I.}
Indeed the square uses \(B^2=0\), and the seventh power uses all ordered products. A zero orbit sum alone generally certifies only the linear term. Exact orders and generation remain to be proved.

\subsection{Root numbering and the parameter}
Use the 56-dimensional minuscule module \(M\) for the simply connected group \cite[Definition 2.2, \S5, Example 5.8(b)]{Geck}. In the zero-sum hyperplane in eight coordinates, number from zero.
\begin{itemize}
\item List the doubled roots \(a_r\): first \(2(e_i-e_j)\) for ordered distinct pairs, then the sign vectors with four plus signs, in lexicographic order of pairs and of positive four-subsets respectively. For the quadrupled weights list \(4(e_i+e_j)-\mathbf1\) for two-subsets in lexicographic order, then their negatives in the same order.
\item Use simple root indices \(0,8,16,24,32,40,125\). Their Gram matrix divided by four is the Cartan matrix. Weight--root dot products divided by eight are \(0,\pm1\) and the 56 weights form a single orbit.
\item The matrix \(D_r\) sends the weight basis row indexed by \(u\) to that indexed by \(u+2a_r\) if \(u\cdot a_r=-8\), and to zero otherwise. The root element is \(U_r(t)=I+tD_r\), by the length-two root strings and the disappearance of signs. A reflection representative \(s_r\) swaps the twelve pairs and fixes the rest. Transposition interchanges opposite roots.
\end{itemize}
For a list \(S\) write \(U_S(t)=\prod_{r\in S}U_r(t)\) in the printed order. Use
\begin{Verbatim}[fontsize=\scriptsize]
A = 0 16 32 125
S = 125 40 24 16 9 1 26 120 18 2 122 110 11 109 12 108 89 105 99 97 79 77 52 54
T = 14 15 21 22 42 43 49 112 113 114 115 118 119 122 124 125
J = 1 4 5 57 58 59 60 61 62 63 64 65 68 69
\end{Verbatim}
and define
\Fit{X_0=U_S(1)U_A(1)U_S(1)^{-1},\qquad Y=(s_0s_8s_{16}s_{24}s_{32}s_{40}s_{125})^6,}
\Fit{V(t)=U_T(1)U_J(t)U_T(1)^{-1},\qquad X(t)=V(t)X_0.}
\Heading{Finite check 1.} For \(U_J(t)\) store the coefficient matrices starting with \(C_0=I\), all others zero. For each \(r\) in turn update \(C_i\gets C_i+C_{i-1}D_r\) in descending order with \(i\ge1\). After fourteen steps all coefficients of degree at least two vanish. Also \(U_T(1)^2=I\). Multiplication over \(\mathbf F_2[t]\) gives \(V(t)=I+tB\) of increment rank 12. The matrix \(B\) commutes with \(X_0\). The seven flattened \(B_i\) have rank six and sum zero. All 49 ordered products vanish. These are the conditions of Lemma 3.1. Direct coefficient multiplication also verifies the square of \(X\) and seventh power of \(XY\); the permutation gives \(Y^3=I\).

Writing 0 for \(X(t)Y\) and 1 for \(X(t)Y^2\) we have
\Fit{\operatorname{tr}_M(00101)=t.}
Indeed convolving the matrix coefficients at every multiplication gives constant and linear trace coefficients 0 and 1 and no higher terms. Thus \(t\) need only have degree \(f\) for the trace condition.

\subsection{Recognition on the 132-dimensional quotient}
Suppose \(q>2\). The two group-theoretic factors of order \((2,q-1)\) are trivial but the Lie algebra contains a scalar. In \(\operatorname{End}(M)\) take the 126 matrices \(D_r\) and, in simple-root order \(s(i)\), the seven \(H_i=\operatorname{diag}(u\cdot a_{s(i)}/8)\). Their flattened rank is 133 and \(I=H_0+H_2+H_6\). With \(L\) their span put
\Fit{W=L/\langle I\rangle,\qquad \dim W=132.}
For conjugation \(D\mapsto g^{-1}Dg\) solve on fixed independent coordinates of \(L\), check all entries, then project by the scalar relation. Since \(X\) is involutory and \(Y\) a constant permutation, the induced matrices \(x=x(t),y\) on \(W\) have degrees at most two and zero. The calculation uses polynomial coefficients throughout.

\Heading{Lemma 3.2.} If \(t\) generates the field and \(W\) is absolutely irreducible for \(H=\langle X(t),Y\rangle\), then \(H=G\).
\begin{proof}
The triangle relations make \(H\) perfect. In a proper maximal overgroup use Craven \cite[Theorem 1.1, Proposition 1.3, Tables 1.1 and 1.2, \S4 and Table 4.1]{Craven}.
\begin{enumerate}
\item A subfield group with \(q_0=2^{f/r}\), \(r\mid f\) prime, has extra factor \((r,(2,q-1))=1\). Its word traces on the prime-field model \(M\) lie in that subfield, contradicting \S3.2. This includes \(E_7(2)\) when \(q=4\).
\item In the remaining even rows of Table 4.1, parabolics preserve algebraic parabolics. Maximal-rank rows, including twisted and extension-field forms and torus normalizers, preserve the connected groups of \cite[theorem on p.~297, Tables 5.1 and 5.2]{LSS}. The groups \(A_1F_4,G_2C_3\) come from connected products \cite[pp.~16--17]{Craven}; the remaining local rows require odd characteristic. For an adjoint description take the reduced identity component of the preimage under the central isogeny. It is normalized and has unchanged dimension. In particular \(\mathrm{PSL}_2(q^7).7\) uses the connected product of seven factors over the algebraic closure. Each such connected subgroup has dimension at least seven and less than 132. Its Lie algebra loses at most one dimension on projection, giving a nonzero proper submodule.
\item The relevant Table 1.1 socles are \(\mathrm{PSL}_2(r)\), \(r=19,27,29,37\), with only \(19,29,37\) at \(q=4\). For higher powers retain the possible normalizer for \(r=8\) in Table 1.2. After Table 4.1 the remaining maximal groups are almost simple by Theorem 4.1. The soluble outer quotient puts \(H\) in the socle. Its group algebra must have image dimension \(132^2=17424\) by absolute irreducibility. For \(r=8,19,27,29\) the orders \(r(r^2-1)/(2,r-1)\) are at most 12180. For 37 the nontrivial characters of the cyclic upper unipotent group have split-torus orbits of length 18. Since \(18\nmid132\), a nonzero fixed space remains and contains a torus eigenline over the closure. This Borel-invariant line has at most 38 conjugates under the socle, too few to span.
\end{enumerate}
This proves generation and thus the three exact orders.
\end{proof}

\subsection{Compression in dimension eighteen}
On \(W\) put \(z=xy\) and \(P=\sum_{i=0}^6z^i\). This is idempotent of rank 18: the ranks of \(P,I-P\) are lower semicontinuous with constant sum 132, hence constant on the geometric affine line, and the first rank at zero is 18. Write \(P=CU,\ UC=I_{18}\).
\Heading{Lemma 3.3.} The unital algebra generated by \(x,y\) is the full matrix algebra if the rows of \(U\) under right multiplication span dimension 132, the columns of \(C\) under left multiplication span dimension 132, and the compressed matrices \(Uw_bC\) generate the full algebra in dimension 18, where
\Fit{w_b=y\left(\prod_{i=1}^{|b|}xy^{1+b_i}\right)x,\qquad b\in\{\varnothing,0,1,00,01,10,11,011,001,101,110\}.}
\begin{proof}
Multiplication of a compressed product on the left by \(C\) and on the right by \(U\) gives \(Pw_1P\cdots w_kP\), including \(P\) for the empty product. Thus the algebra contains \(CMU\) for every matrix \(M\) of size 18. Use matrix units and multiply on both sides independently by words. The two spanning conditions give all outer products, hence the full algebra over the base field and absolute irreducibility.
\end{proof}

\Heading{Finite check 2.} At zero and at every entry of \S3.6, dimensions by length starting at zero are
\begin{center}\begin{tabular}{ll}\toprule
Rows&18,54,72,90,126,132\\
Columns&18,36,54,72,90,126,132\\
Compressed products&1,5,19,69,247,324\\\bottomrule
\end{tabular}\end{center}
Keep the old row and column spans and add both generator images. For products start at the identity, multiply each newly independent matrix on the right by the eleven compressed words, and test independence by elimination on flattened matrices. Retain the original representatives. Length five suffices for all 324 dimensions.

\subsection{Three minors and an effective threshold}
Choose minors only at \(t=0\). Use all rows and columns of \(P\) as the starting sets. For compressed products use the full matrices obtained by the injective map \(M\mapsto CMU\). This gives 324 independent flattened rows at zero without extending any pivot inversions to other parameters.
\begin{center}\begin{tabular}{lrr}\toprule
Minor & Size & Entry degree at most\\\midrule
Rows of \(P\), words of length at most 5&132&\(12+2\cdot5\)\\
Columns of \(P\), length at most 6&132&\(12+2\cdot6\)\\
Flattened products of at most five compressions&324&\(12+5(12+8)\)\\\bottomrule
\end{tabular}\end{center}
Indeed \(\deg P\le12\) and each compressed word contains at most four occurrences of \(x\). The product \(F\) of the three minors satisfies
\Fit{F(0)\ne0,\qquad \deg F\le132(22+24)+324\cdot112=42360.}
At every point with \(F(t)\ne0\) the three tests hold, since the independent products lie in \(P\operatorname{End}(W)P\), of dimension exactly 324. For \(f\ge16\) proper subfields cover fewer than \(2\sqrt q\) values, and
\Fit{q-2\sqrt q\ge65536-512=65024>42360.}
A full-degree \(t\) avoiding the zeros exists. To find one, enumerate full-degree elements until all three rank tests pass. No expansion of \(F\) is needed.

\subsection{The small fields}
Read the bits of each integer as the coefficients of \(h_f(u)\in\mathbf F_2[u]\), low bit first. Take \(t=u\bmod h_f\).
\begin{center}\small\begin{tabular}{lrrrrrrrr}\toprule
\(f\)&2&3&4&5&6&7&8&9\\
Code&7&11&19&37&67&131&285&529\\\midrule
\(f\)&10&11&12&13&14&15&16&17\\
Code&1033&2053&4179&8219&16427&32771&65581&131081\\\bottomrule
\end{tabular}\end{center}
For each modulus, starting at one, shift one place left and XOR with the modulus if bit \(f\) is set. The first return to one takes \(2^f-1\) steps, so all nonzero residues are powers and the quotient is a field. Apply the three tests above. Degrees 16 and 17 overlap the uniform argument. Zero over the binary field serves only to choose minors. The case of two elements uses Pierro directly. The field and rank conditions now hold at the same parameter and Lemma 3.2 proves the even-field theorem.

\section{Four small fields}\label{sec:roots}
From this point on we specify root operations on columns, with products taken in the written order. Transposing the earlier model would require reversing products. Here we rebuild the odd-characteristic model directly.

\Heading{Proposition 4.} For \(q=3,5,7,9\) the elements below generate \(\widetilde S\), satisfy \(X^2=-I,\ Y^3=(XY)^7=I\), and give Hurwitz generators in \(S\).

\subsection{Decoding the root words}
Use Geck's minuscule basis and simply connected realization \cite[Definition 2.2, \S4, Remark 5.2, Example 5.8(b)]{Geck}. The Cartan matrix \(A\) has diagram edges \(13,34,24,45,56,67\). In coordinates paired with the simple coroots, close \((0,0,0,0,0,0,1)\) under \(w\mapsto w-w_i A_{i,*}\) to obtain 56 weights. On each adjacent pair for root \(i\), ordered higher then lower, set \(e_i=E_{12}, f_i=E_{21}\), and set both to zero on singletons. The associated root elements are elementary unipotent blocks over the specified field.

For the three prime fields the letters \(i,10+i,20+i\) denote
\Fit{n_i=(I+e_i)(I-f_i)(I+e_i),\qquad I+e_i,\qquad I+f_i,\qquad 1\le i\le7.}
A negative index means the inverse. Each step \((v,k)\) of Appendix~\ref{sec:words} gives \(g=v(bvb^{-1})^k\). Using the two lists of zero-based indices independently, successively replace \(a,c\) by \(gag^{-1},gcg^{-1}\), respectively. Write the results as \(A_0,C_0\) and put \(B_0=b\). All three square to \(-I\). Set
\Fit{X=A_0B_0,\qquad Y=-B_0C_0,\qquad XY=A_0C_0.}
\begin{center}\begin{tabular}{crrr}\toprule
\(q\)&Initial lengths&Step table&Left and right lengths\\\midrule
3&108,252,540&56&50,50\\
5&465,278,566&112&44,44\\
7&720,304,592&112&44,44\\\bottomrule
\end{tabular}\end{center}

Over nine elements take \(i^2=-1\). A path \((a_1,\ldots,a_m,b)\) denotes \(R=ne_bn^{-1}\), \(n=n_{a_1}\cdots n_{a_m}\). The first initial element is the torus element acting on weight \(w\) by \(i^{w\cdot v}\), \(v=(0,1,0,0,1,2,3)\). The second is the ordered product over the three initial path pairs \(r,s\) of
\Fit{(I-iR_r)(I+iR_s)(I-iR_r)}
For each of the 80 entries \((d,r)\) of the respective list conjugate the current element by multiplying on the left by \(I+dR_r\) and on the right by its inverse. The final sign on the first element is positive. These give \(X,Y\). Use two coordinates modulo three, reducing after each matrix product, so the absolute value of each coordinate sum is at most 112 using balanced residues.

\subsection{Tests on the pair and the prime fields}
All four pairs satisfy the stated powers with each of \(X,Y,XY\) nonscalar. Encode \(XY,XY^2\) as 1,2. Each entry gives a word, an exponent and the order of the powered word modulo scalars. Verify primality by trial division and check that the powered matrix is nonscalar and becomes scalar on raising to the indicated prime. At \(q=3\) the word 1122 has order 1094 on the cover.
\begin{center}\begin{tabular}{cll}\toprule
\(q\)&First triple&Second triple\\\midrule
3&1122, 1, 547&11212, 1, 37\\
5&12, 1, 19531&11212, 19, 829\\
7&1121122, 452, 911&1122, 4446, 181\\
9&112112122, 58, 16493&1121212122, 10, 530713\\\bottomrule
\end{tabular}\end{center}

For the first three fields put \(D=\operatorname{Ad}(X), E=\operatorname{Ad}(Y)\). The following reconstruction also applies in \S5. Use the seven \([e_i,f_i]\) and close the \(e_i\) under conjugation by \(n_j\), normalizing each matrix at its first nonzero entry to remove duplicates. The Weyl group is transitive on roots, and the 126 directions have distinct weight differences. The Cartan determinant two gives independence of the seven diagonals. Flatten the 133 matrices as columns and select 133 independent rows. For each basis element \(B\), solve on those rows for the coordinates of \(XBX^{-1},YBY^{-1}\), checking all \(56^2\) entries. The coordinate columns give \(D,E\).

Form \(T\) as the indicated combination in the order
\Fit{I,\ D,\ E,\ E^2,\ DE,\ ED,\ DE^2,\ E^2D}
Starting with a nonzero column of \(\ker T\) or \(\ker T^{\mathsf t}\), add images of a current basis under \(D,E\) or their transposes until stable.
\begin{center}\begin{tabular}{clrrr}\toprule
\(p\)&Coefficients&Rank&Right span&Left span\\\midrule
3&2,1,0,0,1,2,0,1&132&133&133\\
5&3,2,0,1,2,3,1,1&132&133&133\\
7&5,5,6,2,5,0,3,5&132&133&133\\\bottomrule
\end{tabular}\end{center}
By Cayley--Hamilton the classical adjugate of \(T\) belongs to the generated unital algebra. It has rank one. Independent word multiplication on its two sides yields a spanning set of outer products, proving absolute irreducibility. The first projected prime order exceeds 29 in each case. Lemma 2 applies.

\subsection{Two primes over the field of nine elements}
For \(r=16493,\ s=530713\), modular powering gives
\Fit{\operatorname{ord}_r(9)=14,\qquad \operatorname{ord}_s(9)=18,\qquad \operatorname{ord}_r(3)=28.}
For each displayed degree check the full power and the exponents obtained by dividing by each prime factor. A proper maximal overgroup must have order divisible by both primes. Use the simple-group column in Craven \cite[Theorem 1.1, Corollary 1.2 and Tables 1.1, 4.1]{Craven}.
\begin{itemize}
\item Neither \(\mathrm L_2(29)\) nor \(\mathrm{PGL}_2(19)\) has \(r\). The two classes of \(E_7(3).2\) have maximum fundamental degree 18, less than 28.
\item Divisibility by \(r\) in the remaining rows requires a factor \(9^j-1\) with \(14\mid j\), or \(9^j+1\) with \(j\equiv7\bmod14\). The seven parabolic Levis, local and torus normalizers, and factors such as \(F_4,G_2,C_3,{}^3D_4\) fail. The plus degrees in twisted \(E_6\) are five and nine. The extra triality factor divides \(9^{12}-1\). The split linear factor of dimension eight lacks the seventh plus degree. Apart from the degree-seven extension, the extension-field linear groups of degree two need at most the sixth minus degree. No Weyl group or small extra factor contributes \(r\).
\item Only \(\mathrm{PSL}_2(9^7).7\) and the unitary normalizer in dimension eight remain. The first has prime-to-three part dividing \(7(9^{14}-1)\). The second has, up to small factors, the even minus degrees two through eight and odd plus degrees three through seven. Neither has an eighteenth minus or ninth plus degree to supply \(s\).
\end{itemize}
Thus the projection is full. Although cubing the field coordinates sends each generator to its inverse, the pair cannot be simultaneously conjugated into the prime field. Lemma 1 proves Proposition 4.

\section{Deformations with fixed product in small characteristic}\label{sec:small}

\noindent\textbf{Proposition 5.}
The main theorem holds in the following ranges:
\[
 p=3,\ f\ge3;\qquad p\in\{5,7\},\ f\ge2;\qquad
 11\le p\le67,\ f\ge1 .
\]

We move both generators of the pair over \(\mathbf F_3\) from \S4 along a conjugate root group, keeping the product fixed. For the other primes our starting subgroup normalizes seven commuting factors of rank one. The initial pair thus preserves the sum of their Lie algebras, of dimension 21, on the adjoint module. The fixed product lets us use the same 19-dimensional space to test irreducibility throughout each deformation. We first ensure membership in the required group and then give sufficient conditions on the parameter.

\subsection{Ordering the root operators and defining the line}
Use the 56-dimensional minuscule weight basis of \S4. Matrices act on columns, with the rightmost factor acting first. Write \(A\) for the Cartan matrix, \(e_i,f_i=e_i^\top\) for the simple raising and lowering operators and \(n_i=(I+e_i)(I-f_i)(I+e_i)\) for the Weyl representatives. Put \(n_{-i}=n_i^{-1}\). Only the ordering of the roots matters for the words below. A simultaneous reordering of the weight basis changes none of the tests.

Number the 126 root operators \(E_j\) from zero. Start a list with \(e_1,\ldots,e_7\) in this order, each paired with its root. For each pair \((r,E)\) in order of insertion, with \(r\) a column in the basis of simple roots, compute, for \(i=1,\ldots,7\),
\[
 r'=r-(Ar)_i\mathbf e_i,\qquad E'=n_iEn_i^{-1},
\]
where \(\mathbf e_i\) is the \(i\)th coordinate vector. Append \((r',E')\) only when \(r'\) has not yet appeared. This fixes the signs of the root operators. Each \(n_i\) is a signed permutation matrix. Both \(E_j\) and \(E_j^\top\) have square zero and each defines a root subgroup.

For lists \(J=(j_1,\ldots,j_m)\), \(a=(a_1,\ldots,a_m)\), put
\begin{equation}
\begin{aligned}
 U&=(I+bE_j^\top)(I+a_m E_{j_m})\cdots(I+a_1 E_{j_1}),\\
 D&=U^{-1}(cE_j)U,\qquad c\ne0.
\end{aligned}\tag{5.1}\label{eq:rootline}
\end{equation}
All coefficients lie in the prime field. Hence \(I+tD=U^{-1}(I+tcE_j)U\) lies in \(\widetilde S\) for every \(t\in\mathbf F_q\). Take an initial pair \(X,Y\) with \(X^2=-I,\ Y^3=I\), such that \(Z=XY\) has order seven modulo the centre. Write
\[
 X_t=(I+tD)X,\qquad Y_t=(I+tD)Y,\qquad B=DY.
\]
The following four identities suffice to preserve the triangle relations:
\begin{equation}
\begin{aligned}
 XD+DX&=0,\\
 Y^2B+YBY+BY^2&=YB^2+BYB+B^2Y=B^3=0 .
\end{aligned}\tag{5.2}\label{eq:lineid}
\end{equation}
Indeed, \(X(I+tD)=(I-tD)X\) and \(D^2=0\), giving \(X_t^2=-I\) and \(X_tY_t=Z\). The remaining zero matrices are the nonconstant coefficients of \((Y+tB)^3\). Coefficient checks over the prime field therefore prove the relations over every extension.

\subsection{Seven root subgroups and their normalizers}
For \(5\le p\le67\) we start with seven pairwise commuting rank-one factors. A path \(i_1\cdots i_s\) denotes the conjugate of \(e_{i_s}\) by \(n_{i_1}\cdots n_{i_{s-1}}\), with the conjugating element on the left. The index of a factor, called its axis, runs from zero and is read modulo seven. The table specifies operators \(a_j\) and roots \(r_j\).
\begin{center}
\begin{tabular}{rrr}
\toprule
Axis & Path & Root\\ \midrule
0&6&0000010\\
1&3&0010000\\
2&2&0100000\\
3&7645342&0112111\\
4&13456724563452431&2234321\\
5&5645342&0112210\\
6&765&0000111\\
\bottomrule
\end{tabular}
\end{center}
Since \(r_j^\top A r_k=2\delta_{jk}\) and the root system is simply laced, the positive and negative root subgroups for distinct axes commute. Put \(\mathcal L_j=\{j,j+1,j+3\}\). Every weight \(\lambda\) satisfies
\(\sum_{k\in\mathcal L_j}r_k^\top\lambda\equiv1\pmod2\). Thus the product of the three negative identities in these factors is \(-I\).

Choose \(\iota^2=-1\). The product \(H(v)\) of simple coroot torus elements acts on \(\lambda\) by \(\iota^{v\cdot\lambda}\). Write \(B(v,w)=H(v)n_{w_1}\cdots n_{w_s}\), with the seven entries of \(v\) concatenated below.
\begin{center}\small
\begin{tabular}{cll}
\toprule
Block & \(v\) & \(w\) \\ \midrule
\(B_x\)&0222022&\(3,6,5,4,-5,6,5,4,3,-4,-5,-6\)\\
\(B_1\)&2302131&\(7,6,5,-6,-7,2,4,3,1,-3,-4,7,\)\\
&&\(6,5,2,4,3,1,-3,-4,-2,-5,-6,-7\)\\
\(B_2\)&0220002&\(7,5\)\\
\(B_3\)&0222220&\(3,6,5,4,-5,6,5,4,3,-4,-5,-6\)\\
\bottomrule
\end{tabular}
\end{center}
Conjugate \(B_x,(B_1B_2B_3)^8,a_j\) simultaneously by \(H_*=H(0010101)\), multiplying by \(H_*\) on the left and its inverse on the right. Denote the results by \(x_0,z_0,\widehat a_j\), respectively. All nonzero entries are \(1\) or \(-1\). In the minuscule model the first two elements belong to the simply connected group over the algebraic closure. As they are fixed by Frobenius, they are defined over the prime field. The root subgroups given by the remaining operators and their transposes likewise admit parameters in the prime field.

\noindent\textbf{Finite check S1.}
Encode column \(\lambda\) of a monomial matrix by \((\mu,s)\) if its image is the \(\mu\)th basis vector multiplied by \(\iota^s\). For \(n_{\pm i}\) the new weight is the reflection of \(\lambda\), with exponent two if \(\pm\lambda_i>0\) and zero otherwise. Compose the first entries and add exponents modulo four. Given column outputs \((j',s_j),(k',s_k)\), conjugation sends a matrix unit \(E_{jk}\) to \(\iota^{s_j-s_k}E_{j'k'}\). Applying this column rule gives even final exponents and
\[
\begin{aligned}
 x_0^2&=z_0^7=(x_0z_0)^3=I,\\
 x_0\widehat a_j x_0^{-1}&=\widehat a_{\sigma(j)},&
 z_0\widehat a_j z_0^{-1}&=\widehat a_{\rho(j)},\\
 \sigma&=(0\,1)(2\,5),& \rho&=(0\,1\,2\,3\,4\,5\,6).
\end{aligned}
\]
As orthogonal signed permutations, the two conjugating elements have the same action on the lowering operators. The check uses integers and arithmetic modulo four.

Write \([g_0,\ldots,g_6]\) for a product over the axes. On the \(j\)th axis the map from \(\mathrm{SL}_2\), with \(e=\widehat a_j\), is determined by the two-element root strings and the remaining singletons:
\[
 \begin{pmatrix}a&b\\c&d\end{pmatrix}\longmapsto
 I+(a-1)ee^\top+(d-1)e^\top e+be+ce^\top.
\]

\subsection{Seventeen initial pairs and their directions}
Each triple \(a,b,c\) in the three middle columns represents the traceless matrix
\(\left(\begin{smallmatrix}a&b\\c&-a\end{smallmatrix}\right)\).
The last column is the trace of the indicated word after deformation, verified below. The order of the three matrices matters, particularly in characteristics 23 and 29.
\begin{center}\small
\begin{tabular}{rcccc}
\toprule
 \(p\)&\(P\)&\(N\)&\(L_0\)&\(\operatorname{tr}_{56}(Z^2Y_t)\)\\ \midrule
5&\(0,-1,1\)&\(1,1,3\)&\(3,1,0\)&\(1+2t\)\\
7&\(0,-1,1\)&\(0,2,3\)&\(3,2,2\)&\(4+5t\)\\
11&\(0,-1,1\)&\(0,2,5\)&\(8,4,3\)&\(6t\)\\
13&\(0,-1,1\)&\(0,5,5\)&\(4,4,12\)&\(9t\)\\
17&\(0,-1,1\)&\(0,4,4\)&\(15,15,11\)&\(10t\)\\
19&\(0,-1,1\)&\(1,9,4\)&\(16,6,11\)&\(7+15t\)\\
23&\(1,10,9\)&\(15,13,18\)&\(0,-1,1\)&\(5+13t\)\\
29&\(1,8,7\)&\(6,27,4\)&\(0,-1,1\)&\(5+28t\)\\
31&\(0,-1,1\)&\(0,2,15\)&\(11,10,25\)&\(12+10t\)\\
37&\(0,-1,1\)&\(0,2,18\)&\(13,5,3\)&\(24+12t\)\\
41&\(0,-1,1\)&\(0,2,20\)&\(28,10,24\)&\(2+35t\)\\
43&\(0,-1,1\)&\(0,2,21\)&\(15,5,15\)&\(9+8t\)\\
47&\(0,-1,1\)&\(0,2,23\)&\(32,9,1\)&\(25+8t\)\\
53&\(0,-1,1\)&\(0,2,26\)&\(36,30,8\)&\(5+29t\)\\
59&\(0,-1,1\)&\(23,1,1\)&\(29,17,6\)&\(12t\)\\
61&\(0,-1,1\)&\(0,3,20\)&\(8,1,57\)&\(30+5t\)\\
67&\(0,-1,1\)&\(0,2,33\)&\(23,24,17\)&\(46+36t\)\\
\bottomrule
\end{tabular}
\end{center}

Put \(T=PN,\ F=TL_0\). Row by row, \(\det P=\det N=\det L_0=1\) and \(\operatorname{tr}F=-1\), so \(P^2=N^2=L_0^2=-I_2\) and \(F^3=I_2\). Set
\begin{equation}
 X=x_0[F,F^{-1},T^{-1},P,N,T,L_0],\qquad Z=z_0,\qquad Y=-XZ.
 \tag{5.3}\label{eq:axisxy}
\end{equation}
On squaring, each transposition of \(\sigma\) pairs inverse matrices, and the fixed axes \(3,4,6\) each contribute \(-I_2\). They form \(\mathcal L_3\), so \(X^2=-I\). For \(XZ\), the permutation \(\sigma\rho\) fixes 0 and has cycles \((1\,5\,6),(2\,3\,4)\). The fixed axis carries \(F^{-1}\), and the products on these cycles are \(FL_0T^{-1}=-I_2\) and \(TNP=I_2\), up to cyclic shifts, which give conjugates. The first cycle is \(\mathcal L_5\), proving \((XZ)^3=-I\). Thus \(Y^3=I,\ XY=Z\), and the seven-cycle on the axes shows that \(Z\) has order seven modulo the centre.

All directions use \(j=0\) in \eqref{eq:rootline}, hence \(E_0=e_1\). The common index sequence is
\[
\begin{aligned}J=(&2,12,20,23,26,32,37,40,\\&44,45,50,51,54,56,57,64,\\&65,67,68,69,75,76,78,79,\\&85,87,88,93,96,103,122,125).\end{aligned}
\]
In each row below the first three entries are \(p,c,b\). The remaining four groups give the 32 components of \(a\), including the zeros.
\begin{Verbatim}[fontsize=\fontsize{7}{8}\selectfont]
 p  c  b    a1 ... a8                 a9 ... a16                a17 ... a24               a25 ... a32
 5  1  0    0  2  3  1  3  2  1  3    2  3  3  3  1  0  0  2    1  1  4  1  4  0  2  4    3  1  2  1  0  1  3  2
 7  4  4    2  2  1  2  6  6  2  2    5  0  3  3  6  2  0  1    0  4  1  1  5  3  2  4    1  5  0  5  2  1  1  3
11  9  6    7  8  2  3  9  5 10  2    3  6  3  4  4  4  4 10    5  5  0  6  8  5  6 10    5  3  4  0  0  7  6 10
13 10  7    1  0  3 10  7  7  5 10    2  8  5 12 11  9  0  5   10 12  4  9  5 12  1  9   11  6  7  8  0 11 12  0
17 13 10    2 11  2 15 10  8 16 12    7 11 10 16  4  1  7  4   15  9  9  0 11  8  4  8    4 11 14  1  1  3 14 16
19  8 10    0 15 10 11 12  7  4 14   14  0 16  6 11  1 11  1    0 12  8  7 18 10 13  5   12 13  9 14 16  7  1 14
23 14  5   21 16 16  5  9  8  1  4   16 11  8 19  3  2  8 11   22  3  8 19  6 21  3  5    4 22 12 19 15 12 14 11
29  5 27   14 24 12  0  0 26 14  5   22 27 13  8 13 15  8 15    4 26 16 22 23 18 23  9   16 14  8  1 24 23 14 19
31 27  2   20 22 25 24 15 16 28 13   26  5 16 24 18 17 21 10   19  8  1 27 18 12 20 23   13 19 27  2 20 17 21 17
37 23 35   26 35 10 36  0 29 30 30   32 18 29  8 16 23 23  0   22  9 24 24 14  5 14  2   35 24 17 35  2 20 35 32
41 26 19   16 22  3 23 20 32 36 38    6 39  3  5 36 40 34 16    1 24 32 38 38 13 12 32   33  5 33 28 12 40 29 38
43 19 39   17 10 29 25 14 38 28  3   20 39 38 23  3 30 24 20   13 34  9 33 21  4 41 11    6 41 23 15 23 37 28 29
47 37 40    2 16 10 12 37 24 32 35    8 38 13 42 14 20 44  6    8 33  9  1 46 16  9  7   18  3 36 20 41 10 46 31
53  3 16   11  5 38 49 42 36 11 35   32  9 11  5 42 12  7 11   49 11 24 21 31 11 38 17   32 51 52  4 22 33  9 24
59 24 20   49 21 50 16 39  2 27 22   15 15  9 32  9 57 18 54   42 51  6  9 15 47 43 24   15  0 22 46 15 58 42 31
61 21  0   37 55 12 50  6 23  5 18   30 58 58 51 22 15 51 59   35  5 29 45  0 22  1 10   20 25 16 35 34 39  3 52
67 29 23   20 61  2 30 25 50 10 28   39 19 66  7 52 18 29 66   26 12 45 30 26 28 65  9   42 17 32 29  5 22 34 38
\end{Verbatim}

\noindent\textbf{Finite check S2.}
Starting from \(cE_0\), conjugate first by \(I-bE_0^\top\), then by \(I-a_sE_{j_s}\) in order \(s=32,\ldots,1\), each time with the conjugating element on the left. This gives \(D\). Substitution of \eqref{eq:axisxy} into \eqref{eq:lineid} gives four zero matrices for each row. The traces of \(Z^2Y\) and \(Z^2DY\) give the coefficients in the last column of the first table. All seventeen slopes are nonzero, so
\[
 B_t=Z^2Y_t,\qquad \mathbf F_p(\operatorname{tr}_{56} B_t)=\mathbf F_p(t).
\]
We will also use powers of this word to exclude finite exceptions.

\subsection{The initial pair in characteristic three and a cubic trace}

In characteristic three use the pair over \(\mathbf F_3\) of \S4. Here is a short description in the root numbering of this section. Use the operators \(a_j\) of \S5.2 before torus conjugation and add \(a_7\) given by the path 4563452431. Put
\[
 d_j=(I+a_j^\top)(I+a_j),\qquad m_j=(I+a_j)(I-a_j^\top)(I+a_j),
\]
\[
\begin{aligned}
\mathcal A_0&=d_6d_3d_4n_6^2,\\
\mathcal B_*&=d_5m_6m_3m_5m_4n_3^2n_4^2n_5^2n_6^2,\qquad
\mathcal B_0=\mathcal B_*d_5^{-1},\\
\mathcal C_0&=\mathcal B_*(n_6n_5n_3n_1n_2m_7)^4d_5^{-1}.
\end{aligned}
\]
Using the indices of \S5.1 put \(v_i=I+E_i\).
Take \(g_i=v_i\) for \(i\in\{24,26,28,36,39,41,51,62\}\) and \(g_i=v_i\mathcal B_0v_i\mathcal B_0^{-1}\) otherwise.
Start with \(\mathcal A_0,\mathcal C_0\), respectively. Read the corresponding array left to right, row by row, replacing the current \(H\) by \(g_i H g_i^{-1}\) for each entry \(i\). Write \(\mathcal A_1,\mathcal C_1\) for the results.
\begin{Verbatim}[fontsize=\small]
A
113  19  77 112 108 101  32  88  79 112
113 109 113 123 103  74  45  51  95  20
 63  36  22  44  88  87  63 100 117 121
121  26 112  78 112  94 121 121  57 101
 57  57  67 101 119  44  13  35  63 119
C
 62  13  94  73 107 116  63  25  19  63
 35  96  16  36 117  95  87 109  73 100
 92  24 112 101  78  94 123 101  41  79
 44  61  35 112  67  41  19  69   7  25
 39  16  36  28  51 108  45  94  95  92
\end{Verbatim}
Take \(X=\mathcal A_1\mathcal B_0,\ Y=-\mathcal B_0\mathcal C_1,\ Z=\mathcal A_1\mathcal C_1\).
Multiplication in the weight basis gives
\(\mathcal B_0^2=-I,\ X^2=-I,\ Y^3=Z^7=I\) and \(Z=XY\). Thus this input can also be constructed independently of the other word tables.

Use \(j=123,\ c=1,\ b=0\) in \eqref{eq:rootline} with
\[
\begin{aligned}
 J={}&(118,114,106,105,104,98,97,93,89,85,80,\\
      &\phantom{(}75,70,65,54,50,40,37,26,23,12,2),\\
 a={}&(2,2,2,2,1,2,2,2,2,1,2,1,2,2,2,2,2,1,1,2,2,1).
\end{aligned}
\]
For \(D=U^{-1}E_{123}U\) the four matrices in \eqref{eq:lineid} again vanish. In the notation of \S4, use 1 for \(Z\) and 2 for \(ZY_t\). Multiply in written order to obtain
\[
 A_t=[111212122],\qquad B_t=[1122].
\]
In the polynomial ring substitute \(Z\) and \(ZY+tZDY\) into the first word and multiply by successive convolutions. The five coefficient matrices have traces \(1,0,0,2,0\) in ascending degree. Thus \(\operatorname{tr}_{56} A_t=1-t^3\), which generates \(\mathbf F_3(t)\) for each specialization \(t\) in a finite extension, since cubing is an automorphism of that field. The second word has degree at most two. At zero, \(B_0^{547}=-I\) and \(B_0\) is noncentral, so its projective order is the prime 547. In this characteristic the trace test uses \(A_t\), and all four power tests below use \(B_t\).

\noindent\textbf{Direction check S3.}
For a search using the quadratic constraints \(D^2=DYD=0\), the mixed term of the second equation is \(T_iYT_j+T_jYT_i\). Replacing its second summand by \(T_jT_iY\) can discard valid directions. The latter computation therefore cannot exclude geometric lines at the points over \(\mathbf F_3\) and \(\mathbf F_5\). The characteristic-three direction here is certified directly by conjugation and \eqref{eq:lineid}. The alternative direction in the accompanying conjugation data over \(\mathbf F_5\) has the form \(D_0+uD_1\), with \(u^2=2\) and \(D_0,D_1\) linearly independent over \(\mathbf F_5\). If a nonzero multiple were defined over an odd-degree extension, two coordinate functionals independent on their span would recover both the multiplier and its product with \(u\). This would put \(u\) in that field, which is impossible. In both characteristics five and seven we use the prime-field directions of \S5.3.

\subsection{Absolute irreducibility by compression to dimension nineteen}

Let \(R=\operatorname{Ad}(X_t),\ S_0=\operatorname{Ad}(Z)\), and set
\[
 M=\sum_{j=0}^6 S_0^j,\qquad W=\operatorname{im}M.
\]
Use the seven diagonal matrices \(\operatorname{diag}(\lambda_i)_\lambda\) and the 126 operators \(E_j\) as an adjoint basis. These are the simple coroots for the simply connected group and bases of the root spaces. Independence of the first seven in odd characteristic also follows from the Cartan determinant two. Flatten each matrix row by row and stack the rows into a \(133\times3136\) matrix \(P\). Select its 133 pivot columns from left to right, indexed by \(J'\). Given a basis element \(H\), flatten \(gHg^{-1}\) to a row \(b\). The corresponding adjoint column is
\((b_{J'}P_{*,J'}^{-1})^\top\).
Multiplying the coefficient row back by \(P\) must recover all 3136 coordinates. Apply this to \(X_t\) and \(Z\). Since \(X_t^{-1}=-X_t\), we have \(\deg R\le2\), whereas \(S_0\) is independent of \(t\).

For all eighteen starting points \(M\) has rank 19. Take the first independent columns from the left as \(C\), and solve \(M=CL\). From \(M^2=7M\) we obtain \(LC=7I_{19}\). For \(p=7\) we have \(M=(S_0-I)^6,\ M^2=0,\ LC=0\). Rank 19 here gives nineteen Jordan blocks of size seven, accounting for all 133 dimensions. The image \(W\) is totally isotropic in this case, and Lemma~3 still applies. It uses the nondegenerate form on the whole module and self-adjointness of \(M\), with no inversion of the form on \(W\).

Form the horizontal concatenation
\[
 \mathcal E=[C,\ S_0^jRC\ (0\le j\le6),\ RS_0^iRC\ (2\le i\le5)]
\]
and the five compressed matrices
\[
 K_0=LRC,\qquad K_{i-1}=LRS_0^iRC\quad(2\le i\le5).
\]
For a fixed selection of 425 products of length six, first list
\(T_{25a+5b+c}=K_aK_bK_c\), with \(0\le a,b,c<5\).
For \(0\le j<425\) put \(k_j=(6181j+1537)\bmod15625\).
Row \(j\) of \(\mathcal I\) is the row-major flattening of
\[
 T_{\lfloor k_j/125\rfloor}T_{k_j\bmod125}.
\]
If
\begin{equation}
 \operatorname{rank}\mathcal E=133,\qquad
 \operatorname{rank}\mathcal I=361,
 \tag{5.4}\label{eq:smallranks}
\end{equation}
then the word images of \(W\) span the module and the compressed matrices generate \(\operatorname{End}(W)\) as an algebra. Both ranks persist over the algebraic closure. Lemma~3 gives absolute irreducibility.

\subsection{Degree bounds using fixed-length and shorter words}

At \(t=1\) every row of \S5.3 satisfies \eqref{eq:smallranks}, and \(B_1^n\) is noncentral for all \(n=4,18,57,63\) in each row. In each matrix take a full-rank minor nonzero at that point. Each column of \(\mathcal E\) has degree at most four and each row of \(\mathcal I\) has degree at most 24. Thus the product of the two minors has degree at most
\[
 4\cdot133+24\cdot361=9196.
\]

For \(p=3,17,19\) use shorter compressed words to improve the bound. The respective sample parameters are \(0,1,1\). Deleting all four groups with two occurrences of \(R\) in \(\mathcal E\) leaves rank 133. Use the nineteen columns of \(C\) and complete them by 114 columns to get a minor of degree at most 228. On the compressed space take the identity at level zero and at level \(k\) take
\[
 LRS_0^{i_1}R\cdots S_0^{i_{k-1}}RC,\qquad
 i_j\in\{2,3,4,5\},\quad 1\le k\le7.
\]
Level one consists just of \(LRC\). These matrices are themselves compressed words allowed in Lemma~3. Add their flattened rows level by level, keeping only rows that raise the rank. In all three characteristics the cumulative ranks are
\[
 (h_0,\ldots,h_7)=(1,2,5,13,34,89,233,361).
\]
Counting occurrences of \(R\) at each level bounds the sum of the two minor degrees by
\[
 228+\sum_{k=1}^7 2k(h_k-h_{k-1})=228+4300=4528.
\]
We fix row and column indices in the original matrices at the sample point and then use the corresponding polynomial minors. The divisions used in elimination are confined to the sample.

For each power take an off-diagonal entry or a difference of diagonal entries nonzero at the same point. This suffices since the only scalars in the group are \(\pm I\). The total degree of the four such polynomials is at most \(2(4+18+57+63)=284\) in characteristic three and at most 142 otherwise. Let \(b_p\) bound the sum of their degrees and those of the two minors. The product is nonzero and has at most \(b_p\) roots in the field. By Lemma~4 we may therefore choose \(t\) generating the field when
\begin{equation}
 q>b_p+2\sqrt q .
 \tag{5.5}\label{eq:smallbound}
\end{equation}
The corresponding trace then generates the field as well. The following table omits fields handled in \S4.
\begin{center}\small
\begin{tabular}{rcrl}
\toprule
\(p\)&\(b_p\)&First \(f\) using \eqref{eq:smallbound}&Separate \(f\)\\ \midrule
3&4812&8&3--7\\
5&9338&6&2--5\\
7&9338&5&2--4\\
11, 13&9338&4&1--3\\
17, 19&4670&3&1, 2\\
Primes from 23 to 67&9338&3&1, 2\\
\bottomrule
\end{tabular}
\end{center}
It suffices to check \(q>b_p,\ (q-b_p)^2>4q\) at the first field using the bound in each row. The rest follows by monotonicity. For example \(17^3=4913\), and \(243^2-4\cdot4913=39397>0\). The fixed-length bound 9338 alone would miss this cubic field.

\subsection{The forty-four fields below the bounds}

The fifteen prime fields with \(11\le p\le67\) were tested at \(t=1\) in \S5.6. For the remaining 29 fields take \(\mathbf F_p[T]/(F)\) and \(t=T\bmod F\). Entries within a row follow the indicated order of degrees or primes. The last column gives the trace on the 56-dimensional module of \(A_t\) in characteristic three and \(B_t\) otherwise. Encode \(\sum_j a_jT^j\) by \(\sum_j a_jp^j\) with \(0\le a_j<p\).

\begin{center}\footnotesize
\setlength{\tabcolsep}{3pt}
\begin{tabular}{rcll}
\toprule
\(p\)&\(f\)&\(F(T)\) in order&Trace codes\\ \midrule
3&3,4,5&\(T^3+2T+1,\ T^4+T+2,\ T^5+2T+1\)&8,55,55\\
3&6,7&\(T^6+T+2,\ T^7+T^2+2\)&55,55\\
5&2,3,4,5&\(T^2+2,\ T^3+T+1,\ T^4+2,\ T^5+4T+1\)&all 11\\
7&2,3,4&\(T^2+1,\ T^3+2,\ T^4+T+1\)&all 39\\
11&2,3&\(T^2+1,\ T^3+T+4\)&both 66\\
13&2,3&\(T^2+2,\ T^3+2\)&both 117\\
17,19,23,29&2&\(T^2+3,\ T^2+1,\ T^2+1,\ T^2+2\)&170,292,304,817\\
31,37,41&2&\(T^2+1,\ T^2+2,\ T^2+3\)&322,468,1437\\
43,47&2&\(T^2+1,\ T^2+1\)&353,401\\
53,59,61,67&2&\(T^2+2,\ T^2+1,\ T^2+2,\ T^2+1\)&1542,708,335,2458\\
\bottomrule
\end{tabular}
\end{center}

\noindent\textbf{Finite check S4.}
In all 29 extensions we get \eqref{eq:smallranks} and \(B_t^n\ne\pm I\) for each \(n=4,18,57,63\). In characteristic three the four groups of columns with two occurrences of \(R\) in \(\mathcal E\) can again be omitted. The following algorithm verifies the entries without precomputed field tables.
\begin{enumerate}
\item For each modulus of degree \(f\) check \(T^{p^f}\equiv T\pmod F\) and
\(\gcd(F,T^{p^{f/\ell}}-T)=1\) for every prime \(\ell\mid f\). The first test forces the degree of every irreducible factor to divide \(f\), and the others exclude proper divisors. Thus \(F\) is irreducible. Multiply by polynomial convolution followed by reduction in descending degree.
\item Obtain \(X,Y,Z,D\) over the prime field as in \S\S5.1--5.4. Substitute \(t\) and check \(X_t^2=-I,\ Y_t^3=I,\ X_tY_t=Z\). Starting at \(I\), right multiply by successive letters to obtain the trace word and \(B_t\), and compare the trace with the table. Starting anew at \(I\), right multiply by \(B_t\) up to 63 times and compare with both \(I\) and \(-I\) at the four specified steps.
\item Compute \(R,S_0,C,L\) as in \S5.5 and check \(CL=M,\ LC=7I_{19}\) by multiplication. In each of \(\mathcal E,\mathcal I\), scan the columns from left to right, using the first nonzero pivot among unused rows, normalizing it and clearing entries below it. The respective pivot counts are 133 and 361. Use the same procedure over prime fields in \S5.6, augmenting by successive levels for the shorter words.
\item For instance, \(p=3,\ f=3\) gives \(T^3=T-1\), so \(1-T^3=2-T\) has code 8. For \(p=5,\ f=2\) we have \(T^2=-2\) and the trace \(1+2T\) has code 11. A prime-field specialization of this trace would not suffice.
\end{enumerate}

Whether by \eqref{eq:smallbound} or direct evaluation, the same pair gives absolute irreducibility on the adjoint module, a trace generating the prescribed field, and four noncentral powers. In characteristic five this section deals only with proper extensions of the prime field. The trace condition therefore also eliminates the three sporadic groups of Lemma~2. Lemmas 2 and 1 yield generation in the simple quotient and its simply connected cover, with actual orders \((2,3,7)\) and \((4,3,7)\), respectively. This proves Proposition~5.

\section{An eight-dimensional subgroup and an inner twist in large characteristic}\label{sec:large}

\noindent\textbf{Proposition 6.} \emph{The main theorem holds for every
\(p\ge71\) and every \(f\ge1\).}

We again keep the product of order seven fixed. To find a suitable root
direction we first work in an eight-dimensional representation. We arrange
for three translates of a four-space to contain a common three-space.
A volume vector of the four-space then gives a family of pairs on a root
group line. We choose the base point of this line on a genus-one curve,
then choose the parameter on the line. For \(q<18000\), explicit formulas
and a finite verification in \S\ref{large:small} replace both choices.

\subsection{Root elements from four-vectors}\label{large:four}
Work over \(k=\overline{\mathbf F}_p\). Let \(V\) be a column space of
dimension eight with a volume form \(\mathrm{vol}\). In the real
coordinate hyperplane of sum zero, take the roots
\[
 e_i-e_j\quad(i\ne j),\qquad
 r_I=\sum_{i\in I}e_i-\tfrac12\sum_{j=0}^7e_j\quad(|I|=4).
\]
The inner product of two roots of the second kind is the intersection size
minus two. Their inner products with difference roots are differences of
indicator values. These formulas show closure under root reflections.
The first six consecutive differences together with \(r_{\{4,5,6,7\}}\)
give the diagram \(E_7\), so their reflections generate all 126 roots
displayed here. The seven consecutive differences give a full-rank
subsystem \(A_7\). Modulo its root lattice all four-subset roots are
congruent and their class has order two. Since the cocharacter lattice of
a simply connected group is the coroot lattice, the homomorphism
\[
 \iota:\mathrm{SL}(V)\longrightarrow G(k)
\]
defined by the subsystem root groups and coroots has kernel of order two
on a maximal torus. Its kernel is central, hence equals \(\{\pm I_8\}\).

The adjoint module restricted via this map has the following model with
an invariant symmetric form:
\[
 \mathfrak g=\mathfrak{sl}(V)\perp\bigwedge^4 V,\qquad
 (A,B)=\operatorname{tr}(AB),\qquad (d,e)=\mathrm{vol}(d\wedge e).
\]
The actions are conjugation and the fourth exterior power. Indeed the
remaining 70 root spaces have the weights of this exterior power. Starting
at the highest four-subset, apply the simple lowering operators that
move individual indices by one place. Two saturated paths with the same
endpoints differ by interchanges of disjoint, nonadjacent moves and thus
give the same vector. Every nontrivial string has two weights, which also
determines the raising operators. This identifies the module. With the
trace pairing on the first summand, the invariant form on the second
summand is a nonzero multiple of the exterior product pairing. A common
rescaling of the latter basis makes this multiple one. The bracket on the
first summand is the commutator, and \([A,d]=A\cdot d\) is the
differential of the exterior power. The remaining brackets have values in
the first summand by the root lattice cosets and are determined by
invariance:
\[
 \operatorname{tr}([d,e]A)=(A\cdot d,e).
\]
This normalized bracket and the root spaces are defined over the prime
field. Raising the coordinates to the \(q\)-th power preserves the split
torus and each root group. This defines a split Frobenius, lifting to the
simply connected group, denoted by \(F_q\). In particular, we have no
rationality requirement on the rescaling that identified the bases.
If \(i^2=-1\), the element \(iI_8\) acts trivially on both summands and
lies outside \(\ker\iota\). Thus \(\iota(iI_8)=z\), the unique
nonidentity central element of \(G\).

For a nonzero decomposable four-vector \(d\), write \(U_d(u)\) for
the corresponding root element of the simply connected group. Then
\begin{equation}\tag{6.1}\label{large:ad}
 \operatorname{Ad}(U_d(u))=I+u\operatorname{ad}(d)
                 +\tfrac12 u^2\operatorname{ad}(d)^2 .
\end{equation}
For a coordinate four-vector this is the root string formula. A special
linear change of basis gives the general case. If the supporting
four-spaces meet in dimension three, choose coordinates for both with
three indices in common. The roots have inner product one and their sum
is not a root, so the root groups commute. Every linear combination of
the two vectors changes just the last factor after the common triple
wedge. More explicitly, adding a multiple of one last vector to the other
is an elementary change of basis. Its conjugation on the root group is
given by a single root string step, yielding the product of the two
root elements with signs determined by the differential. Thus the
four-vector parameters add under multiplication. For equal supports use
addition within a single root group. These identities hold in the simply
connected group, since the commuting unipotent groups in question meet
the center of order two trivially.

\subsection{A common three-space}\label{large:common}
Choose an ordered basis \(u_0,\ldots,u_6,w\), with the first seven
indices read modulo seven. In this section \(X,Y,Z\) are eight by eight
matrices. Lowercase letters with a subscript denote the modified elements
in the simply connected group. Take
\[
 v^2(K+7)+K^2+K-35=0,\qquad K\ne0,\qquad
 L=(v-1)/2,\quad r=(1+i)/K,\quad \ell=(1+i)L.
\]
Put
\[
 a=r\sum_{j=0}^6 u_j,\qquad e=\ell(a+i u_{-1}+u_0)+u_{-2}-u_1.
\]
Specify the columns of \(X\) as follows, using the last equation to
complete the matrix:
\[
\begin{aligned}
 Xu_0&=a,\qquad Xu_1=-u_{-1},\qquad Xu_{-1}=-i u_1,\\
 Xu_2&=ie,\qquad Xu_3=w,\qquad Xw=iu_3,\\
 Xu_{-2}&=u_2-\ell(iu_0+u_1+a)-u_{-1},\\
 Xu_4&=iu_0/r-\sum_{0\le j\le6,\ j\ne4}Xu_j.
\end{aligned}
\]
Define
\[
 Zu_j=u_{j+1},\qquad
 Zw=-X\{\ell(a+i u_{-2}+u_{-1})+u_{-3}-u_0\},\qquad Y=-iXZ.
\]

\smallskip\noindent\textbf{Symbolic verification G1.}
For \(c=Zw-w\), both the last coordinate and the sum of the first
seven coordinates vanish, so \(Z^7=I\). We also have
\[
 X^2=iI,\qquad XZX=-Z^{-1}XZ^{-1}.
\]
It follows that \((XZ)^3=-iI\), whence \(Y^3=I,\ XY=Z\). The orders of
the determinants divide two, three and seven, respectively, and
\(\det Z=\det X\det Y\), so all three determinants equal one.

Here are details for verifying these identities. Let \(P_7\) be the
permutation matrix on the first seven vectors sending \(u_j\) to
\(u_{j+1}\). The last entry of \(Zw\) is one by the column formulas.
Thus the leading block of \(Z^{-1}\) is \(P_7^\top\), and its upper
right block is \(-P_7^\top c\), using the first seven entries of \(c\).
Set \(v=2L+1\) and clear the denominators of the differences in the
claimed identities over \(\mathbf Q(i)[L,K]\). These denominators involve
only powers of two and \(K\). In each numerator repeatedly replace
\begin{equation}\tag{6.2}\label{large:reduce}
 K^2=-(4L^2+4L+2)K-28(L^2+L-1).
\end{equation}
This leaves zero coefficients of \(1,K\) in every entry.

Now let
\[
 W=\langle u_0,u_1,u_{-1},a\rangle,\quad
 W_3=\langle a,u_0,i u_{-1}\rangle,\quad
 d=u_0\wedge u_1\wedge u_{-1}\wedge\sum_{j=0}^6u_j .
\]
We have \(Xa=iu_0\). On \(W\), \(X\) exchanges two pairs of directions
with determinant \(-i\) on each pair, so \(Xd=-d\). The matrix \(Y\)
cycles the three indicated basis vectors of \(W_3\) in order. Another
reduction by \eqref{large:reduce} gives
\[
 Yu_1=e,\qquad Ye+e+u_1=\ell(a+u_0+i u_{-1}).
\]
Wedging the second identity with a volume vector of \(W_3\) gives
\(d+Yd+Y^2d=0\). All three supports contain \(W_3\). Hence we can
apply the addition rule of \S\ref{large:four}. For
\[
 x_u=U_d(u)\iota(X),\qquad y_u=U_d(u)\iota(Y)
\]
we obtain identities in the simply connected group:
\[
\begin{aligned}
 x_u^2&=U_d(u)U_{Xd}(u)\iota(X^2)=z,\\
 y_u^3&=U_d(u)U_{Yd}(u)U_{Y^2d}(u)\iota(Y^3)=1,\\
 x_u y_u&=U_d(u)U_{Xd}(u)\iota(XY)=\iota(Z),\qquad \iota(Z)^7=1 .
\end{aligned}
\]
The cycle makes \(Z\) nonscalar, so even its conjugation action has order
seven. Both generators therefore have nontrivial images in the central
quotient. The orders upstairs are precisely four, three and seven.

\subsection{Descent of the whole line}\label{large:descent}
Choose an affine point on the curve
\[
 \mathcal C:\quad 4b^2=-(h^4+26h^2+141),\qquad
 h,b\in\mathbf F_q,\qquad h^2\ne-5 .
\]
Set \(v=ih\) and \(K=-(v^2+1)/2+ib\). Substitution gives
\eqref{large:reduce}, and \(K=0\) would force \(v^2=5\), which is
excluded. If \(q\equiv1\pmod4\), we can take \(i\in\mathbf F_q\)
and already have a construction over this field.

If \(q\equiv3\pmod4\), work first over \(\mathbf F_{q^2}\) in dimension
eight. A bar means the \(q\)-th power, and a star is conjugate transpose.
Then
\[
 \bar i=-i,\qquad \bar L=-1-L,\qquad \bar K=-K-(4L^2+4L+2).
\]
Define a Hermitian matrix \(H\) by its leading block \(H_0\) of size
seven and its last column, with indicator brackets and differences taken
modulo seven in the first formula:
\[
\begin{aligned}
 (H_0)_{jk}&=i\big([k-j=3]-[k-j=4]\big),\\
 H_{77}&=H_{07}=0,\qquad H_{j7}=H_{j-1,7}-(H_0c)_j\quad(1\le j<7).
\end{aligned}
\]
Complete the last row by Hermitian symmetry. Put
\(W_0=(u_0,u_1,u_6,\sum_{j=0}^6u_j)\). After substituting for the
conjugates, reduction by \eqref{large:reduce} gives
\[
 X^*HX=Z^*HZ=H,\qquad W_0^*HW_0=0,\qquad
 \det H=14(L^2+L-1)=7(v^2-5)/2 .
\]
The denominator \(\bar K\), when present, is also nonzero since
\(K\bar K=7(v^2-5)\). Therefore \(W\) is maximal totally isotropic.
Choose \(Q\) with \(W_0^*HQ=I_4\) and let \(P_0=(W_0,Q)\). Then
\[
 H'=P_0^*HP_0=\begin{pmatrix}0&I_4\\I_4&B\end{pmatrix},
 \qquad \det H'=1 .
\]
Use \(\iota\) on \(P_0^{-1}XP_0,P_0^{-1}ZP_0\) and let \(d'\) be
the wedge of the first four new basis vectors. We claim that every
\(u\in\mathbf F_q\) is now available simultaneously.

On the four-subset basis define \(J(e_I)=\epsilon(I,I^c)e_{I^c}\),
with the sign of the indicated concatenation relative to the volume
element. This preserves the wedge pairing and intertwines the actions of
\(g\) and \(g^{-\top}\) on the fourth exterior power. By the bracket
formula of \S\ref{large:four}, it combines with \(A\mapsto-A^\top\)
on the first summand to give a Lie algebra automorphism. By
\eqref{large:ad} and the difference root formulas it takes every root
group to the opposite root group. The negative identity on the roots
belongs to the Weyl group of \(E_7\), as can also be seen by multiplying
the seven orthogonal reflections in \S5.2. Adjust a representative by
the torus to match the seven nonzero scalars on simple root groups.
This gives the same automorphism, an inner automorphism \(\theta\).
On lifting to the simply connected group, \(\theta\) still induces
inverse transpose on the image of the parameter group. The maps agree
in the adjoint group, and their difference lies in the finite center,
hence is trivial by connectedness.

Put
\[
 F'=\operatorname{Int}(\iota(H'^{-1}))\circ\theta\circ F_q .
\]
It induces \(g\mapsto H'^{-1}(\bar g^\top)^{-1}H'\) in the eight-dimensional
model, so it fixes the images of the indicated unitary matrices.
Also \(J\) takes the wedge of the first four basis vectors to that of the
last four with positive sign, and \(H'^{-1}\) takes the latter four vectors
back individually to the first four. Thus \(F'\) acts on \(U_{d'}\)
by the \(q\)-th power on the parameter. By Lang's theorem for connected
groups over finite fields (\emph{Algebraic groups over finite fields},
Theorem~1 and its corollary), writing \(F'=\operatorname{Int}(a)F_q\)
we can solve \(a=g^{-1}F_q(g)\). Conjugation by the same \(g\) carries
all the fixed points of \(F'\) into \(\widetilde S\).

To compare parameters choose \(\lambda\in k^\times\) with
\(\det(\lambda P_0)=1\). Conjugation by this special linear matrix
returns the pair to the original eight-dimensional coordinates and takes
\(d'\) to \(\lambda^4d\). The available parameters in the old coordinates
thus form the line \(\lambda^4\mathbf F_q\), with exactly \(q\) elements
including zero. In counting bad values on this line we need no assumption
that \(\lambda^4\in\mathbf F_q\).

\subsection{The kernel line of an alternating matrix}\label{large:kernel}
Put \(R=\operatorname{Ad}(x_u),\ S_0=\operatorname{Ad}(\iota(Z))\).
Write \(G_0\) for the Gram matrix of the form in \S\ref{large:four} and set
\[
 N=I+S_0+\cdots+S_0^6,\qquad E=\operatorname{im}N.
\]
The eight-dimensional matrix \(Z\) has a seven-cycle and a trivial
one-dimensional quotient. It is semisimple here. Thus 1 has multiplicity
two and every other seventh root has multiplicity one. The fixed
dimension on \(\mathfrak{sl}(V)\) is \(2^2+6-1=9\). On the fourth
exterior power the numbers of choices of four indices of exponent sum
zero modulo seven, using zero, one or two exponent-zero basis vectors,
are \(3,4,3\), respectively. Hence \(\dim E=19\). The restriction of
the form to \(E\) is nondegenerate since \(N/7\) is a self-adjoint
projection.

Choose 19 columns of \(N\) to form \(C\) and put \(A=RC\). We test
three conditions.
\begin{enumerate}
\item The matrix \([C,\ S_0^jA\ (0\le j\le6),\ RS_0^iA\
(2\le i\le5)]\) has rank 133.
\item The alternating matrix \(B=A^\top G_0(S_0^3-S_0^4)A\) has rank 18.
\item For \(0\ne\beta\in\ker B\), the images of \(C\beta\) under words
in the five operators
\[
 T_0=NR,\qquad T_j=NRS_0^jR\quad(2\le j\le5)
\]
span the nineteen-dimensional space \(E\).
\end{enumerate}
Only when recording images of the kernel line do we write digits
in order of application, so that \(02\) means \(T_2T_0C\beta\).
For the uniform argument we use the following nineteen words:
\begin{equation}\tag{6.3}\label{large:words}
 \varnothing,\ 0,\ 2,\ 3,\ 02,\ 03,\ 04,\ 20,\ 22,\ 23,\ 24,\
 32,\ 33,\ 34,\ 020,\ 022,\ 023,\ 024,\ 030.
\end{equation}

\smallskip\noindent\textbf{Sufficiency of the tests.}
Since \(S_0^{-1}=S_0^6\) and \(S_0\) is an isometry, \(B\) is alternating.
If \(C\) failed to have full column rank then \(\ker C\subseteq\ker B\)
would give equality, contradicting \(C\beta\ne0\). Hence \(C\) is a
basis matrix for \(E\). Put
\[
 T=\left.NR(S_0^3-S_0^4)R\right|_E .
\]
As \(R=R^{-1}\), we have \((Cv,TCw)=7v^\top Bw\). Thus \(T\) is
skew-adjoint of rank 18 with kernel \(kC\beta\). By Cayley--Hamilton,
its classical adjugate is in the unital compressed algebra. It has
rank one, image \(kC\beta\) and kernel \(\operatorname{im}T=(kC\beta)^\perp\).

On \(E\) the bilinear adjoints satisfy \(T_0^*=T_0,\ T_j^*=T_{7-j}\).
If all word images of a nonzero vector lay in the orthogonal complement of
the kernel line, the vector would be orthogonal to all word images of the
line, contradicting condition 3. Any nonzero invariant subspace of the
compressed algebra thus contains the line by the rank-one operator and
equals \(E\). This argument also works when the line is isotropic.
Writing \(N=CL\) identifies the five restrictions to \(E\) with the
corresponding compressed words. Condition 1 and Lemma~3 now give
irreducibility over the algebraic closure on the adjoint module.

By Lemma~2 it remains to verify, on the same pair, that \(D_u=RS_0^3\)
satisfies
\begin{equation}\tag{6.4}\label{large:exclude}
 D_u^n\ne I\quad(n=4,18,57,63),\qquad
 \mathbf F_p(\operatorname{tr}D_u)=\mathbf F_q .
\end{equation}
Changing bases, embedding afresh and removing the inner twist in
\S\ref{large:descent} amount to conjugation of the pair over \(k\) and
nonzero rescaling of the parameter. We may use either set of corresponding
coordinates, transporting the chosen basis of \(E\) when necessary.

For the field test we first compute the trace at zero. With
\(M=XZ^3,\ t=1-2L^2-2L=(3-v^2)/2\), we obtain
\[
 \operatorname{tr}M=\operatorname{tr}(M^{-1})=t,\qquad
 \operatorname{tr}\big(\textstyle\bigwedge^4 M\big)=t^2 .
\]
The first equalities follow by the column calculation of
\S\ref{large:common}. For the last set \(e_0=1\), use
\[
 j e_j=\sum_{a=1}^j(-1)^{a-1}e_{j-a}\operatorname{tr}(M^a)
 \qquad(1\le j\le4),
\]
reduce by \eqref{large:reduce} each time and take \(e_4\). The
conjugation block has trace \(t^2-1\), whence
\begin{equation}\tag{6.5}\label{large:zerotrace}
 \operatorname{tr}D_0=2t^2-1=2\big((3+h^2)/2\big)^2-1 .
\end{equation}

\subsection{Integer certificates at two Gaussian rational points}\label{large:g2}
We first show geometric nonvanishing of the functions needed for the
tests. Take \(i^2=-1,\ v=i/12\), and \(K=49/9\) or \(-103/16\).
Both choices satisfy the parameter equation of \S\ref{large:common}.
At each point take \(u=2\) for the three rank tests and \(u=0\) for the
four powers. Here each function need only be nonzero somewhere.
Section~\ref{large:select} will select a simultaneous parameter over the
required field.

\smallskip\noindent\textbf{Coordinates and scales.}
In the first block use the matrix units in row order, omit the last one,
and replace the seven remaining diagonal units by \(E_{jj}-E_{77}\).
The coordinates of a traceless matrix are its first 63 entries. In the
other block use four-subsets in lexicographic order. For
\(g\in\mathrm{SL}(V)\), form \(\mathcal A(g)\) from
\(A\mapsto gAg^{-1}\) and the matrix of all minors of order four.
For \(D=\operatorname{ad}(d)\), the map from the first block to the
second is \(A\mapsto-A\cdot d\). Recover the reverse map uniquely from
\(D^\top G_0+G_0D=0\). Here \(d\) expands into four signed basis terms.
Rational arithmetic gives an integral matrix \(2D\) with 172 nonzero
entries of absolute value at most two, attaining two, and \(D^3=0\).

\smallskip\noindent\textbf{Integer verification G2.}
Use indices starting at zero. Let \(s_R\) be the least common denominator
of the real and imaginary parts of the entries of \(\mathcal A(X)\).
Let \(s_S\) be the corresponding common denominator for all
\(\mathcal A(Z^j)\), \(0\le j\le6\), together. Form the Gaussian integer
matrices
\[
 \widehat R=(I+2D+2D^2)s_R\mathcal A(X),\qquad
 \widehat S_j=s_S\mathcal A(Z^j),\qquad
 \widehat N=\sum_{j=0}^6\widehat S_j .
\]
Here \(2D^2\) is also integral. Using the same scale on all powers,
including the zeroth, preserves relative coefficients in the sum and in
the skew-adjoint difference. For the norm of the determinant of \(A+iB\)
one can compute the integer
\[
 \left|\det\begin{pmatrix}A&-B\\B&A\end{pmatrix}\right|.
\]
Take columns
\[
 0,1,2,3,4,5,6,7,56,63,64,65,67,68,69,71,74,76,84
\]
of \(\widehat N\) for \(\widehat C\), and set
\(\widehat A=\widehat R\widehat C\).
\begin{enumerate}
\item Take the first 133 columns of
\([\widehat C,\ \widehat S_j\widehat A\ (0\le j\le6)]\). Denote the
norm of their determinant by \(d_1\).
\item In \(\widehat B=\widehat A^\top G_0(\widehat S_3-\widehat S_4)\widehat A\),
take the leading block \(B_*\) of order 18. Write \(d_2\) for its
determinant norm. For \(y\) the first 18 entries of the last column,
solve \(w=B_*^{-1}y\) over the Gaussian rationals. Clear denominators in
\(\binom{w}{-1}\) by the least common denominator of real and imaginary
parts to obtain \(\widehat\beta\), and check \(\widehat B\widehat\beta=0\).
\item Apply \eqref{large:words} to \(\widehat C\widehat\beta\), using
\(\widehat N\widehat R\) for the digit zero and
\(\widehat N\widehat R\widehat S_j\widehat R\) for each other digit \(j\).
In the matrix of these nineteen columns reduced modulo 101 with \(i=10\),
scan rows from the top, retaining the first nineteen successive rank
increases. With those indices, compute the determinant norm \(d_3\) in
the original Gaussian integer matrix. The modular calculation serves only
to select rows.
\end{enumerate}
At primes dividing none of the three norms or the two scales the rank
tests therefore hold. In particular \(d_3\) keeps the cleared kernel
vector nonzero upon reduction. For polynomial dependence on the curve
point, take the signed Pfaffian column for the unscaled matrix \(B\),
\[
 \beta_j^{\rm pf}=(-1)^j\operatorname{Pf}(B_{\widehat j,\widehat j})
 \qquad(0\le j\le18),
\]
where the indicated row and column are deleted. Pfaffian expansion gives
\(B\beta^{\rm pf}=0\). The square of the last entry is the determinant
of the leading block of order 18. Thus the two kernel vectors differ by a
nonzero scalar at every usable point and the same nineteen rows still
yield a nonzero minor.

For the four powers let \(b_0\) be the least common positive denominator
of the real and imaginary parts of \(XZ^3\). In \((b_0XZ^3)^n\) take all
off-diagonal entries and all differences of diagonal entries from the
first one. Write \(a_n\) for the gcd of the norms of these Gaussian
integers. If \(p\nmid b_0a_n\), this power is nonscalar, so its
conjugation action on the traceless block is nontrivial. For each point put
\[
 \Delta=d_1d_2d_3\,s_Rs_S b_0\prod_{n\in\{4,18,57,63\}}a_n ,
\]
and remove all factors \(2,3,5,7\) to obtain \(\Delta'\). The integer
results below include the bit lengths of the norms as intermediate checks.
\begin{center}
\small
\begin{tabular}{crrrrl}
\toprule
\(K\)&\(u\) (ranks)&\(s_R\)&\(s_S\)&\(b_0\)&bits in \(d_1,d_2,d_3\)\\
\midrule
\(49/9\)&2&12446784&4064256&169344&16784, 4240, 21258\\
\(-103/16\)&2&97772544&82944&355968&14706, 3864, 20836\\
\bottomrule
\end{tabular}
\end{center}
The untruncated positive integers give
\(\gcd(\Delta'_1,\Delta'_2)=841=29^2\). Thus every \(p\ge71\) has a
usable row for either reduction of \(i\). At \(p=103\) the second
value of \(K\) reduces to zero, but 103 divides its \(s_R\) and already
discards this row. The surviving row proves geometric nonvanishing of
three rank minors and four entries testing nonidentity. Rationality of
these two sample points over the target field is unnecessary.

\subsection{Simultaneous choices on the curve and the line}\label{large:select}
The quartic on the right of the equation for \(\mathcal C\) has constant
term of absolute value \(141=3\cdot47\), and discriminant 112 when
regarded as a quadratic in \(h^2\). Thus it has no multiple root in our
characteristics. The smooth completion is a double cover with four
branch points and has genus one. By Hasse--Weil (Stichtenoth,
\emph{Algebraic Function Fields and Codes}, 2nd ed., \S5.2), after
discarding at most two points at infinity we have
\[
 \#\mathcal C(\mathbf F_q)\ge q-1-2\sqrt q .
\]
Use \(v,K\) as coordinates over \(k\). At both points at infinity
\(v\) has a simple pole. The equation
\[
 K^2+(v^2+1)K+7(v^2-5)=0
\]
gives sum \(-(v^2+1)\) and product \(7(v^2-5)\) for the two roots.
Hence \(K\) has a double pole on one branch and tends to \(-7\) on the
other. Its two simple zeros lie over \(v^2=5\). Discarding these two
fibers costs at most four points.

We bound all entries of each matrix by one common pole divisor. If the
matrix also depends on \(u\), the divisor bounds all its coefficients
in that parameter.
\begin{itemize}
\item Only the last column of \(Z\) varies. In \(Zw-w\) replace the
fraction \(-2(1+i)(L^2+L-1)/K\) by
\((1+i)(K+4L^2+4L+2)/14\). The remaining terms are linear combinations of
\(1,L,L^2,K\). The last columns of \(Z^j\) and their inverses require
only cyclic shifts and addition, hence have poles of order at most two
at both points at infinity. Minors of order four use the last column at
most once and the conjugation block uses it at most twice. Thus the
common pole divisor for \(S_0^j,N,C\) has degree at most eight.
\item For \(X\) and \(X^{-1}=-iX\), the pole orders at the two points
at infinity and the two zeros of \(K\), with the pole of \(K\) listed
first, are at most \(2,1,1,1\). The conjugation block doubles these
bounds. In the exterior power calculation replace column four by the
sum of the first seven columns, an invertible constant column operation.
The four varying columns are \(a,ie,Xu_{-2},iu_0/r\). The sum of their
pole orders at the pole of \(K\) is at most \(0+1+1+2=4\), and at the
other point at infinity it is at most two. At the zeros of \(K\) all
polar parts are along \(\sum_j u_j\), so the wedge has at most a
simple pole. Hence a common pole divisor for \(R\) has degree at most
ten. Its degree in \(u\) is at most two since the root direction is fixed.
\end{itemize}
Fix a usable set of indices from \S\ref{large:g2}. Evaluate the first
three tests below at \(u=2\) and a nonzero entry for each of the four
power tests at \(u=0\). We obtain nonzero rational functions on the
curve.
\begin{center}
\small\setlength{\tabcolsep}{4pt}
\begin{tabular}{lll}
\toprule
Test & Pole degree on the curve & Degree in \(u\)\\
\midrule
First 133 columns & \(133(8+10+8)=3458\)&\(133\cdot2=266\)\\
Leading Pfaffian & \(9(2(8+10)+8)=396\)&\(9\cdot4=36\)\\
Word minor & \(19(8+396+3(8+10+8+10))=9728\)&\(19(36+3\cdot4)=912\)\\
Four entries & \(142(10+8)=2556\)&\(142\cdot2=284\)\\
\bottomrule
\end{tabular}
\end{center}
The first row uses only columns with at most one \(R\). The second row
also bounds each entry of \(\beta^{\rm pf}\). The third starts from
\(C\beta^{\rm pf}\). Each word takes at most three steps, each with
at most one \(N\), one \(S_0^j\) and two factors \(R\). In the last row
\(4+18+57+63=142\), and for each \(n\) we use an entry of \(D_u^n-I\)
that is nonzero at parameter zero at the chosen sample point.

A nonzero rational function has at most as many zeros as the degree of
its pole divisor. After at most \(3458+396+9728+2556=16138\) further
deletions, the rank and power tests at each remaining point can therefore
be imposed by nonzero polynomials in \(u\). By \eqref{large:zerotrace},
each trace value at zero comes from at most four values of \(h\), hence
at most eight curve points. Lemma~4 bounds the union of proper subfields
by \(71\sqrt q/70\). Therefore
\[
 q-1-2\sqrt q>4+16138+8\cdot71\sqrt q/70
\]
suffices for a base point meeting the tests above with trace at zero
generating the field.

Fix such a point. On the line of \(q\) parameters from
\S\ref{large:descent}, the rank and power tests exclude at most
\(266+36+912+284=1498\) values. For every \(a_0\) in a proper subfield,
the polynomial \(\operatorname{tr}D_u-a_0\) has degree at most two
and does not vanish at zero. Thus it excludes at most two more values,
also on a scalar multiple of the field. It suffices that
\[
 q>1498+2\cdot71\sqrt q/70 .
\]
At \(q=18000\) the differences between left and right sides, multiplied
by 70, exceed 34410 and 1135970 respectively, using \(\sqrt{18000}<135\).
Both differences are increasing thereafter. Thus for each \(q\ge18000\)
a single parameter on a rational line meets all three rank conditions
and \eqref{large:exclude}. After conjugating as in \S\ref{large:descent},
Lemmas~1 and 2 give generation.

\subsection{A uniform algorithm for the 2058 fields below the bound}\label{large:small}
It remains to treat \(p\ge71,\ p^f<18000\). Since \(71^3>18000\),
only \(f=1,2\) occur. Trial division up to the square root for every
integer from 71 through 17999, followed by taking all admissible positive
exponents at each prime, gives the following partition.
\begin{center}
\small
\begin{tabular}{lrl}
\toprule
Condition & Fields & Realization\\
\midrule
\(f=1,\ p\equiv1\pmod4\)&1009&Split over the prime field\\
\(f=1,\ p\equiv3\pmod4\)&1036&Unitary matrices and inner twist\\
\(f=2\)&13&Split over the quadratic field\\
\bottomrule
\end{tabular}
\end{center}

\noindent\textbf{Reconstructing all parameters.}
Compute throughout in \(\mathbf F_p[j]/(j^2-m)\), encoding \(a+cj\)
by \(a+pc\) with \(0\le a,c<p\). For \(p\equiv3\pmod4\), set \(m=-1\)
and \(i=j\). For \(p\equiv1\pmod4\) use the least quadratic nonresidue
\(m\ge2\) and let \(i\) be the least nonnegative representative of a
square root of \(-1\) in the prime field. In both cases set \(u=1\)
\emph{after} the change of basis below. Thus the parameter in the old
coordinates is \(\lambda^4\) with the determinant normalization above.
The split construction applies when \(q\equiv1\pmod4\), including
all the quadratic fields here. Only \(f=1,\ p\equiv3\pmod4\) uses \(H\)
and the inner twist.

For prime fields, take the first \(h=0,\ldots,14\) satisfying
\(h^2\ne-5\) for which
\[
 -(h^4+26h^2+141)/4
\]
is a square, allowing zero. For \(b\) take the larger of the two least
nonnegative square-root representatives, taking zero for a double root.
The frequencies sum to 2045, verifying sufficiency of the endpoint 14.
\begin{center}
\small\setlength{\tabcolsep}{4pt}
\begin{tabular}{lrrrrrrrrrrrrr}
\toprule
\(h\)&0&1&2&3&4&5&6&7&8&9&10&11--13&14\\
\midrule
Fields&1005&519&260&135&74&19&19&8&3&1&1&0&1\\
\bottomrule
\end{tabular}
\end{center}
For quadratic fields use the following encodings. The last column
gives the coefficient of \(j\) to be checked in the adjoint word trace.
Even when \(p\equiv3\pmod4\), the target quadratic field itself contains
\(i\), so these rows do not require the unitary descent.
\begin{center}
\small
\begin{tabular}{rrrr}
\toprule
\(p\)&\(h\)&\(b\)&\([j]\operatorname{tr}D_1\)\\
\midrule
71&214&2929&41\\
73&147&4875&23\\
79&80&3347&6\\
83&84&6399&6\\
89&268&6074&8\\
97&486&6017&29\\
101&405&6146&86\\
103&104&9500&6\\
107&322&9403&77\\
109&110&9338&12\\
113&227&11590&64\\
127&382&13344&97\\
131&394&13783&101\\
\bottomrule
\end{tabular}
\end{center}

\noindent\textbf{Field-by-field verification G3.}
For each \(p,f\) perform the following steps separately. Select pivots
in increasing column order, taking the first unused row with nonzero
pivot in the first available column.
\begin{enumerate}
\item Check \(4b^2=-(h^4+26h^2+141)\) and \(h^2\ne-5\).
Compute \(v,K,X,Y,Z\) by \S\S\ref{large:common}--\ref{large:descent}.
Check \(X^2=iI,\ XY=Z,\ Y^3=Z^7=I\).
\item Start \(P_0\) with the four columns of \(W_0\). In the split case
complete by \(u_3,u_4,u_5,w\). Independence follows from the coefficient
of \(u_2\) in the sum vector. In the inner twist case check
\(X^*HX=Z^*HZ=H,\ W_0^*HW_0=0\). For \(J_0=W_0^*H\), let \(P_1\)
consist of the columns of the identity indexed by the four pivot
columns of \(J_0\). Use \(Q=P_1(J_0P_1)^{-1}\) for the last four
columns of \(P_0\). In either case embed \(P_0^{-1}XP_0,P_0^{-1}ZP_0\)
afresh, with \(d'\) the wedge of the first four basis vectors.
\item Take \(D=\operatorname{ad}(d')\) in the ordered basis of
\S\ref{large:g2}. Check \(D^\top G_0+G_0D=0,\ D^3=0\).
Put
\[
 R=(I+D+D^2/2)\mathcal A(P_0^{-1}XP_0),\qquad
 S_0=\mathcal A(P_0^{-1}ZP_0).
\]
Check \(R^2=(RS_0)^3=S_0^7=I\) and \(R^\top G_0 R=S_0^\top G_0 S_0=G_0\).
\item Compute the rank of \(N\) and take for \(C\) the actual columns
of \(N\) with pivot indices. Compute the ranks of the horizontal
concatenation and the alternating matrix \(B\) in \S\ref{large:kernel}.
Solve \(B\beta=0\), setting the sole free coordinate to one. From
\(E_0=\langle C\beta\rangle\), perform three steps
\[
 E_{a+1}=E_a+\sum_{j\in\{0,2,3,4,5\}}T_jE_a .
\]
At each step it suffices to act on a basis. For every field the four
results, with indices as in \S\ref{large:kernel}, are
\[
 \big(\operatorname{rank}N,\ \operatorname{rank}[C,\ S_0^j A,\ RS_0^i A],
 \ \operatorname{rank}B,\ \dim E_3\big)=(19,133,18,19).
\]
Thus the same sufficiency proof works for every field, without assuming
that the fixed list \eqref{large:words} works below the bound.
\item Compute the trace of \(D_1=RS_0^3\). Its \(j\)-coefficient is
zero for every prime field, and has the indicated nonzero value for every
quadratic field. Starting with each of the first two coordinate columns
\(e_0,e_1\), successively multiply on the left by \(D_1\) up to 63
times. For \(n=4,18,57,63\) check the first coordinate of
\((D_1^n-I)e_0\). This is nonzero except for the six prime fields and
powers in the table. At each exception the first coordinate of
\((D_1^n-I)e_1\) is nonzero.
\begin{center}
\begin{tabular}{rl}
\toprule
\(n\)&Primes requiring the second column\\
\midrule
4&101, 1877\\
57&181, 229, 1229\\
63&797\\
\bottomrule
\end{tabular}
\end{center}
\end{enumerate}
These operations are exact finite-field calculations. With pairs of
integers, \((a+cj)(b+dj)=(ab+mcd)+(ad+bc)j\). The listed bases give
\(|m|<100\) in every case. Each entry in a matrix product accumulates
at most 133 terms and its absolute value in either component before
reduction is bounded by \(133\cdot101\cdot18000^2<2^{43}\).

For example, at \(p=71\) we have \(j^2=-1\). For the prime field take
\((h,b,u)=(0,36,1)\), giving trace 39 with the inner twist. Over the
quadratic extension the split model uses encodings \((214,2929,1)\).
The trace has code \(2940=29+41\cdot71\), so it generates this quadratic
field. In each calculation the ranks, trace and four powers refer to the
same parameter.

Thus in all fields below the bound one parameter gives the three rank
conditions, a trace generating the field, and the four nonidentity
powers in \eqref{large:exclude}. Section~\ref{large:descent} and
Lemmas~1 and 2 show that the pair generates the simply connected group
and its quotient over the required field, with orders \((4,3,7)\)
and \((2,3,7)\), respectively. Together with \S\ref{large:select} this
proves Proposition~6.\hfill\(\square\)

\section{Assembly of the field ranges}\label{sec:cover}
\begin{proof}[Proof of the main theorem]
For two elements use \cite[Theorem 5]{Pierro}. For higher powers of two, the seven conjugate increments have zero sum and pairwise zero products, so the deformation preserves the triangle relations. In the 132-dimensional simple quotient the two spans and compressed algebra at rank 18 give minors of total degree
\Fit{132(22+24)+324\cdot112=42360.}
The selected trace is the parameter. Section~\ref{sec:even} covers \(f\ge16\) uniformly and degrees 2 through 15 by the displayed moduli, with overlap at 16 and 17. There is no central kernel on rational points.

For \(3,5,7,9\) use Proposition 4, with the adjugate test in the three prime fields and two prime divisors for the same pair over nine elements.

For the remaining small characteristics Section~\ref{sec:small} fixes the product and hence the compression space. Characteristic three starts at the pair over three elements; five and seven use separate starting points. Check membership and the relations in dimension 56, Lemma 3 in dimension 133, then the field and power conditions of Lemma 2 on the same point. Here is the first exponent used for the bound \(q>b+2\sqrt q\) and the separate degrees outside Proposition 4.
\begin{center}\small\begin{tabular}{lrrl}\toprule
Characteristic&\(b\)&From degree&Separate degrees\\\midrule
3&4812&8&3--7\\
5&9338&6&2--5\\
7&9338&5&2--4\\
11,13&9338&4&1--3\\
17,19&4670&3&1,2\\
23,29,31,37,41,43,47,53,59,61,67&9338&3&1,2\\\bottomrule
\end{tabular}\end{center}
For instance \(17^3-2\sqrt{17^3}>4670\), whereas the bound 9338 would fail. The shorter words require their own nonvanishing minors.

For \(p\ge71\), Section~\ref{sec:large} uses four-spaces and either the split realization or an inner twist according as a primitive fourth root is rational or not. Integer minors at two Gaussian rational samples supply at least one witness in each characteristic. The successive choices on the curve and the line require
\Fit{q-1-2\sqrt q>4+16138+8\cdot\frac{71}{70}\sqrt q,\qquad q>1498+2\cdot\frac{71}{70}\sqrt q.}
Both inequalities are strict at 18000 and the margins increase thereafter. Below this threshold we have 1009 split prime fields, 1036 prime fields requiring the twist, and thirteen quadratic extensions. The individual tests impose the same recognition conditions. Each argument provides one rational pair meeting all tests. Lemma 1 gives generation and the claimed orders on the cover and on the quotient.
\end{proof}

\appendix
\section{Root words for the four small fields}\label{sec:words}
\subsection{Conjugations over the prime fields}
In consecutive groups of seven, A--G stand for \(n_i\), H--N for \(I+e_i\), O--U for
\(I+f_i\). Lower case denotes the inverse. Each entry starts with a digit \(k\)
followed by \(v\), representing \(v(bvb^{-1})^k\) as in \S4.1. Read left to right and
number from zero. The following 56 entries suffice in characteristic three. In
characteristics five and seven append 56 entries by replacing the word part of each
entry by its square, keeping the digit unchanged.
\begin{Verbatim}[fontsize=\scriptsize]
1L 1AHa 1DKd 1FLf 1GNg 1CAHac 1DBIbd 0EDIde 1DCJcd 0EDJde 0FEKef 1GFMfg 1DCAHacd
1CDBIbdc 0EDBIbde 0EDCJcde 0FEDKdef 1BDCAHacdb 1EDCAHacde 0FECDIdcef 1GFEDKdefg
1EBDCAHacdbe 1FEDCAHacdef 1DECDBIbdced 0FECDBIbdcef 1GFEDBIbdefg 1GFEDCJcdefg
1DEBDCAHacdbed 1FEBDCAHacdbef 1GFEDCAHacdefg 1FDECDBIbdcedf 1GFECDBIbdcefg
1CDEBDCAHacdbedc 1FDEBDCAHacdbedf 1GFEBDCAHacdbefg 1FCDEBDCAHacdbedcf
1EFDEBDCAHacdbedfe 1GFDEBDCAHacdbedfg 1GEFDECDBIbdcedfeg 1EFCDEBDCAHacdbedcfe
1GFCDEBDCAHacdbedcfg 1GEFDEBDCAHacdbedfeg 1FGEFDECDBIbdcedfegf 1DEFCDEBDCAHacdbedcfed
1GEFCDEBDCAHacdbedcfeg 1FGEFDEBDCAHacdbedfegf 1BDEFCDEBDCAHacdbedcfedb
1GDEFCDEBDCAHacdbedcfedg 1FGEFCDEBDCAHacdbedcfegf 1GBDEFCDEBDCAHacdbedcfedbg
1FGDEFCDEBDCAHacdbedcfedgf 1FGBDEFCDEBDCAHacdbedcfedbgf 1EFGDEFCDEBDCAHacdbedcfedgfe
1EFGBDEFCDEBDCAHacdbedcfedbgfe 1DEFGBDEFCDEBDCAHacdbedcfedbgfed
1CDEFGBDEFCDEBDCAHacdbedcfedbgfedc
\end{Verbatim}
\subsection{Initial words and step indices}
Ignore line breaks within each word \(a,b,c\). The decimals after L and R are successive step indices acting on \(a\) and \(c\), respectively.

\Heading{Field of order three.}
\begin{Verbatim}[fontsize=\scriptsize]
a =
GFSfgGFLfgGFDECDPdcedfgGFDECDIdcedfgACDEFGBDEFCDEBDCOcdbedcfedbgfedcaACDEFGBDEFCDEBD
CHcdbedcfedbgfedcaMtMMtM
b =
EFDECDPdcedfeEFDECDIdcedfeGFLfgGFsfgGFLfgGFDECDIdcedfgGFDECDpdcedfgGFDECDIdcedfgEFDE
CDIdcedfeEFDECDpdcedfeEFDECDIdcedfeACDEFGBDEFCDEBDCHcdbedcfedbgfedcaACDEFGBDEFCDEBDC
ocdbedcfedbgfedcaACDEFGBDEFCDEBDCHcdbedcfedbgfedcaCCDDEEFFEFDECDidcedfeEFDECDpdcedfe
c =
EFDECDPdcedfeEFDECDIdcedfeGFLfgGFsfgGFLfgGFDECDIdcedfgGFDECDpdcedfgGFDECDIdcedfgEFDE
CDIdcedfeEFDECDpdcedfeEFDECDIdcedfeACDEFGBDEFCDEBDCHcdbedcfedbgfedcaACDEFGBDEFCDEBDC
ocdbedcfedbgfedcaACDEFGBDEFCDEBDCHcdbedcfedbgfedcaCCDDEEFFMtMLsLJqJHoHIpIDEFCDEBDCHc
dbedcfedDEFCDEBDCocdbedcfedDEFCDEBDCHcdbedcfedMtMLsLJqJHoHIpIDEFCDEBDCHcdbedcfedDEFC
DEBDCocdbedcfedDEFCDEBDCHcdbedcfedMtMLsLJqJHoHIpIDEFCDEBDCHcdbedcfedDEFCDEBDCocdbedc
fedDEFCDEBDCHcdbedcfedMtMLsLJqJHoHIpIDEFCDEBDCHcdbedcfedDEFCDEBDCocdbedcfedDEFCDEBDC
HcdbedcfedEFDECDidcedfeEFDECDpdcedfe
L =
50 4 32 49 47 43 12 37 34 49 50 48 50 55 45 31
18 19 40 5 25 14 6 17 37 36 25 42 52 54 54 9
49 33 49 39 54 54 22 43 22 22 27 43 53 17 2 13
25 53
R =
24 2 39 30 46 51 25 8 4 25 13 41 3 14 52 40
36 48 30 42 38 7 49 43 33 39 55 43 16 34 17 23
13 49 27 16 4 29 1 8 15 3 14 10 19 47 18 39
40 38
\end{Verbatim}
\Heading{Field of order five.}
\begin{Verbatim}[fontsize=\scriptsize]
a =
MtMMtMGFLfgGFLfgGFSfgGFSfgGFLfgGFLfgGFlfgGFSfgGFlfgGFDECDIdcedfgGFDECDIdcedfgGFDECDP
dcedfgGFDECDPdcedfgGFDECDIdcedfgGFDECDIdcedfgGFDECDidcedfgGFDECDPdcedfgGFDECDidcedfg
ACDEFGBDEFCDEBDCHcdbedcfedbgfedcaACDEFGBDEFCDEBDCHcdbedcfedbgfedcaACDEFGBDEFCDEBDCOc
dbedcfedbgfedcaACDEFGBDEFCDEBDCOcdbedcfedbgfedcaACDEFGBDEFCDEBDCHcdbedcfedbgfedcaACD
EFGBDEFCDEBDCHcdbedcfedbgfedcaACDEFGBDEFCDEBDChcdbedcfedbgfedcaACDEFGBDEFCDEBDCOcdbe
dcfedbgfedcaACDEFGBDEFCDEBDChcdbedcfedbgfedca
b =
EFDECDPdcedfeEFDECDPdcedfeEFDECDIdcedfeGFLfgGFsfgGFLfgGFDECDIdcedfgGFDECDpdcedfgGFDE
CDIdcedfgEFDECDIdcedfeEFDECDpdcedfeEFDECDIdcedfeACDEFGBDEFCDEBDCHcdbedcfedbgfedcaACD
EFGBDEFCDEBDCocdbedcfedbgfedcaACDEFGBDEFCDEBDCHcdbedcfedbgfedcaCCDDEEFFEFDECDidcedfe
EFDECDpdcedfeEFDECDpdcedfe
c =
EFDECDPdcedfeEFDECDPdcedfeEFDECDIdcedfeGFLfgGFsfgGFLfgGFDECDIdcedfgGFDECDpdcedfgGFDE
CDIdcedfgEFDECDIdcedfeEFDECDpdcedfeEFDECDIdcedfeACDEFGBDEFCDEBDCHcdbedcfedbgfedcaACD
EFGBDEFCDEBDCocdbedcfedbgfedcaACDEFGBDEFCDEBDCHcdbedcfedbgfedcaCCDDEEFFMtMLsLJqJHoHI
pIDEFCDEBDCHcdbedcfedDEFCDEBDCocdbedcfedDEFCDEBDCHcdbedcfedMtMLsLJqJHoHIpIDEFCDEBDCH
cdbedcfedDEFCDEBDCocdbedcfedDEFCDEBDCHcdbedcfedMtMLsLJqJHoHIpIDEFCDEBDCHcdbedcfedDEF
CDEBDCocdbedcfedDEFCDEBDCHcdbedcfedMtMLsLJqJHoHIpIDEFCDEBDCHcdbedcfedDEFCDEBDCocdbed
cfedDEFCDEBDCHcdbedcfedEFDECDidcedfeEFDECDpdcedfeEFDECDpdcedfe
L =
46 49 0 22 26 61 83 91 75 1 29 86 30 70 32 2
94 101 28 59 79 65 77 61 83 39 85 88 63 93 66 84
72 63 86 3 98 82 23 60 20 22 62 53
R =
35 7 67 5 0 84 108 43 47 92 56 25 9 101 84 65
92 104 77 29 19 71 57 72 49 14 58 77 101 60 69 80
65 7 0 76 74 98 3 18 30 56 44 106
\end{Verbatim}
\Heading{Field of order seven.}
\begin{Verbatim}[fontsize=\scriptsize]
a =
MtMMtMGFsfgGFsfgGFLfgGFLfgGFSfgGFSfgGFSfgGFLfgGFLfgGFlfgGFSfgGFlfgGFlfgGFlfgGFDECDpd
cedfgGFDECDpdcedfgGFDECDIdcedfgGFDECDIdcedfgGFDECDPdcedfgGFDECDPdcedfgGFDECDPdcedfgG
FDECDIdcedfgGFDECDIdcedfgGFDECDidcedfgGFDECDPdcedfgGFDECDidcedfgGFDECDidcedfgGFDECDi
dcedfgACDEFGBDEFCDEBDCocdbedcfedbgfedcaACDEFGBDEFCDEBDCocdbedcfedbgfedcaACDEFGBDEFCD
EBDCHcdbedcfedbgfedcaACDEFGBDEFCDEBDCHcdbedcfedbgfedcaACDEFGBDEFCDEBDCOcdbedcfedbgfe
dcaACDEFGBDEFCDEBDCOcdbedcfedbgfedcaACDEFGBDEFCDEBDCOcdbedcfedbgfedcaACDEFGBDEFCDEBD
CHcdbedcfedbgfedcaACDEFGBDEFCDEBDCHcdbedcfedbgfedcaACDEFGBDEFCDEBDChcdbedcfedbgfedca
ACDEFGBDEFCDEBDCOcdbedcfedbgfedcaACDEFGBDEFCDEBDChcdbedcfedbgfedcaACDEFGBDEFCDEBDChc
dbedcfedbgfedcaACDEFGBDEFCDEBDChcdbedcfedbgfedca
b =
EFDECDPdcedfeEFDECDPdcedfeEFDECDPdcedfeEFDECDIdcedfeGFLfgGFsfgGFLfgGFDECDIdcedfgGFDE
CDpdcedfgGFDECDIdcedfgEFDECDIdcedfeEFDECDpdcedfeEFDECDIdcedfeACDEFGBDEFCDEBDCHcdbedc
fedbgfedcaACDEFGBDEFCDEBDCocdbedcfedbgfedcaACDEFGBDEFCDEBDCHcdbedcfedbgfedcaCCDDEEFF
EFDECDidcedfeEFDECDpdcedfeEFDECDpdcedfeEFDECDpdcedfe
c =
EFDECDPdcedfeEFDECDPdcedfeEFDECDPdcedfeEFDECDIdcedfeGFLfgGFsfgGFLfgGFDECDIdcedfgGFDE
CDpdcedfgGFDECDIdcedfgEFDECDIdcedfeEFDECDpdcedfeEFDECDIdcedfeACDEFGBDEFCDEBDCHcdbedc
fedbgfedcaACDEFGBDEFCDEBDCocdbedcfedbgfedcaACDEFGBDEFCDEBDCHcdbedcfedbgfedcaCCDDEEFF
MtMLsLJqJHoHIpIDEFCDEBDCHcdbedcfedDEFCDEBDCocdbedcfedDEFCDEBDCHcdbedcfedMtMLsLJqJHoH
IpIDEFCDEBDCHcdbedcfedDEFCDEBDCocdbedcfedDEFCDEBDCHcdbedcfedMtMLsLJqJHoHIpIDEFCDEBDC
HcdbedcfedDEFCDEBDCocdbedcfedDEFCDEBDCHcdbedcfedMtMLsLJqJHoHIpIDEFCDEBDCHcdbedcfedDE
FCDEBDCocdbedcfedDEFCDEBDCHcdbedcfedEFDECDidcedfeEFDECDpdcedfeEFDECDpdcedfeEFDECDpdc
edfe
L =
64 7 99 13 48 8 64 11 83 106 50 69 21 82 79 88
101 100 76 84 25 93 79 21 62 20 93 5 14 14 49 76
92 110 13 49 73 46 90 99 8 46 11 52
R =
26 100 52 56 51 110 79 66 97 51 43 46 14 6 12 86
34 101 55 22 15 82 45 65 36 85 49 60 73 28 2 86
43 86 51 6 21 98 41 111 8 2 55 57
\end{Verbatim}
\subsection{The field of nine elements}
The final digit in a path is the simple root index, and the earlier digits form the reflection word. Use the initial pairs \((6,5),(3,1),(2,4563452431)\) in that order. Form the torus element and three-factor product of \S4.1 and conjugate successively by the signed paths with coefficients \(+1,-1\). L acts on the torus and R on the product.
\begin{Verbatim}[fontsize=\scriptsize]
L =
-2431 +4 -7634524311 +7634524311 +3452431 +311 +453422 +76542
+7654 -5431 -724563452431 -5645342 -7655 +5645342 -675645342 +66
-75645342 +76524311 -652431 +33 +67245634524311 +452431 -65433 +5
-6524311 -6543 +542 +44 -65431 +67563452431 +7645342 +542
-765342 +5422 +5 -3 -76 +13456724563452431 -76544 -65433
+31 +56745634524311 -765342 -5674563452431 -675645342 +652431 -56453422 -764524311
-634524311 -67563452431 -653422 -342 +765422 +4 -342 -1
+567245634524311 +65422 -431 +52431 +5645342 +765 +65422 -4524311
+4 +245634524311 -634524311 -63452431 -6452431 -654 +645342 -7655
+5645342 +6542 +7245634524311 -7654 +674563452431 -311 +765422 -1
R =
+5422 -55 -56452431 -33 -134567245634524311 +763452431 +7 +7645342
-765433 +675634524311 -6544 +645342 +4563452431 -652431 -4311 +77
+6542 -567245634524311 -2431 +64524311 -7245634524311 -311 +65 -765342
+431 -53422 -75645342 +654311 +4567245634524311 +422 -652431 -7563452431
+76524311 +6543 -431 +1 +1 +4567245634524311 +766 +13456724563452431
-765433 -65 -76542 -7645342 +43 +6543 +54 -4311
+76 +564524311 +675645342 -6 -3456724563452431 -67245634524311 -7655 +134567245634524311
-5634524311 -745634524311 +756452431 -245634524311 -6453422 +765422 +5431 +653422
+3456724563452431 +544 +55 +76524311 +5431 -54311 -564524311 -765342
+76 +134567245634524311 +433 -45342 +422 -13456724563452431 -7655 +675634524311
\end{Verbatim}
All these checks are exact. Read a long word from the right, multiplying from the left on each adjacent pair of weights by its two-by-two matrix. For nine elements construct each direction from matrix units by signed permutation conjugation. If \(R^2=0\), update by \(T=(I+dR)B\), then \(B=T-dTR\) using the updated \(T\). Check the three power identities, nonscalarity and the projected orders of the powered words before applying \S4.2 or \S4.3.

\parthead{Computational data and acknowledgements}
The finite computations use exact arithmetic. The root numbering, input data and tests are specified in the text. The accompanying computational note describes the available verification files, dependencies and limits of the reruns. No public repository identifier is assumed.

OpenAI Codex assisted with mathematical exploration, proof development, programming, computational checks and preparation of the English text.

\end{document}